\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Strict separation of covering thresholds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Strict Separation of Covering Thresholds at Every Prescribed Finite Order},
  pdfkeywords={matroids, rank excess, submodularity, covering thresholds, multilinear representations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}

\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\rk}{rk}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Strict Separation of Covering Thresholds\\ at Every Prescribed Finite Order}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A list of matrices covers a simultaneous rank test if one matrix in the list approximates every row of the test. Each complex matrix must dominate the scaled matroid rank on every subset and have the prescribed total rank. We count absolute rank excess per copy. The resolution is the number of columns per element. For each $J\ge2$ we construct a finite matroid on which the error threshold for subexponential lists is strictly below that for bounded lists, simultaneously for $2\le j\le J$ rows. The gap has a positive lower bound independent of $J$. When the allowed resolutions are unbounded and the budget lies in the separating interval, a linear list suffices even at a shared resolution. Every list needs at least $ct/\log(2t)$ matrices on $t$ copies. The fractional covering number stays bounded. We identify the bounded-list threshold by a product-distribution formula and prove that the thresholds coincide for one row or a finite resolution set. On the same examples the subexponential threshold increases at a higher order of size $O(J)$.
\end{abstract}

\section{The two covering questions}

Suppose a matrix gives an upper estimate for every subset rank of a matroid. We may keep a list of such matrices and choose one after seeing the tests. Two questions arise as the number of copies grows. How much error can we save by letting the list grow slowly? Does the answer change if the chosen matrix must serve several tests at once?

For one row the saving is zero. With two tests, even a linear list can improve on every constant list. The crucial freedom is to increase the number of columns representing one element. This makes a single position capable of influencing the errors on a long word. Our construction makes this influence useful on the success event of a covering matrix, while a fixed pair of product distributions still forces a higher mean cost on every matrix.

\subsection{Witnesses and lists}
Let $M$ be a nonempty finite loopless matroid on $E$, with rank function $f$ and total rank $r$. Let $[t]=\{1,\ldots,t\}$. At \emph{resolution} $m\in\N=\{1,2,\ldots\}$ a witness $g$ on $M^{\oplus t}$ is a complex matrix with $m$ columns per element per position, of total rank $mtr$. Its rank on the columns indexed by a word $X\in(2^E)^t$ is denoted by $h_g(X)$. We require
\begin{equation}\label{eq:excess}
 Z_g(X):=h_g(X)-m\sum_{i=1}^t f(X_i)\ge0\qquad\text{for every }X .
\end{equation}
Equivalently, the columns of each product of target bases are independent and the total rank is correct. For example, a generic $mtr\times mt|E|$ matrix works since there are finitely many products of bases. Columns may mix different positions. The budget is $xt$ in \emph{absolute} rank units, with no division by $m$. Write $A_m(M)=\min_g\max_X Z_g(X)$ at length one.

At order $j$, a word consists of $t$ columns from $\mathcal A_j=(2^E)^j$. Thus the row index specifies a test and the position index specifies a copy of $M$. We allow repeated rows. If $Y=(Y_{li})$ is such a word, write $Y_l=(Y_{l1},\ldots,Y_{lt})$. A witness covers a word if its excess on each of the $j$ rows is at most $xt$. Every word must be covered. For a nonempty set of allowed resolutions (the menu) $\mathcal M\subseteq\N$ use either rule
\begin{itemize}
\item $v$ (variable): each witness may use its own $m\in\mathcal M$,
\item $c$ (common): the list uses one $m\in\mathcal M$, chosen anew at each length.
\end{itemize}
Write $I_{\diamond,j}(t,x)$ for the minimum list size and $F_{\diamond,j}(t,x)$ for the minimum total nonnegative weight with covering weight at least one on every word. Here $\diamond=v,c$, and infeasibility gives $+\infty$. At a fixed length and budget there are only finitely many possible subsets of words covered, even across resolutions. Thus finite lists suffice in the fractional problem too. Define
\[
 \widehat B_{\diamond,j}
   =\inf\{x\ge0:\log(1+I_{\diamond,j}(t,x))=o(t)\}.
\]
A bounded list means that the number of matrices is bounded independently of $t$. Its matrices may depend on $t$. For example, a family of lists with $I(t,x)=t^2$ would be subexponential but unbounded.

All logarithms are natural. Replacing $I$ by $F$ gives the same threshold. Indeed $F\le I$ and sampling $\lceil F(1+t\log|\mathcal A_j|)\rceil$ times from normalized weights leaves fewer than one word uncovered in expectation.

\subsection{The mean values}
For a column distribution $P$ let $P_l$ be its $l$th row marginal. For each block length $k$ sample $k$ independent columns from $P$. Entries within a column may be dependent. We charge the largest of the $j$ expected row costs using the same witness for all rows. Define
\begin{align}
 G_{m,j}(P)&=\inf_{k\ge1,\ g\ \mathrm{at}\ m}
     \max_{1\le l\le j} k^{-1}\E_{P_l^{\otimes k}}Z_g,\qquad
 B_{m,j}=\max_P G_{m,j}(P), \label{eq:mean}\\
 B_{v,j}&=\max_P\inf_{m\in\mathcal M}G_{m,j}(P),\qquad
 B_{c,j}=\inf_{m\in\mathcal M} B_{m,j}.\nonumber
\end{align}
Only the marginals enter $G_{m,j}$, but the coupling matters when a column must be compatible or when success is required on all rows at once. In $B_{v,j}$ the resolution can respond to $P$. In $B_{c,j}$ the resolution is chosen before $P$. The maxima exist by upper semicontinuity, since the infima are over continuous functions on a compact simplex. The value $B_{\diamond,j}$ will equal the infimum budget for which $I_{\diamond,j}(t,x)$ stays bounded for all sufficiently large $t$.

For sets $A,B$ the modular defect is
$\partial_f(A,B)=f(A)+f(B)-f(A\cup B)-f(A\cap B)$. A pair is modular if its defect is zero.
A basis is \emph{adapted} to a column if it contains a basis of each entry. A column admitting such a basis is \emph{compatible}. Let $C_{m,j}$ be the maximum in $B_{m,j}$ restricted to laws supported on compatible columns. Every single letter is compatible. For two letters, sharing a basis in this sense forces zero modular defect, by counting the selected basis elements on their union and intersection.

\begin{example}[One column]\label{ex:parallel}
Take parallel elements $a,b$ and a coloop $c$. At resolution one the columns $(1,0)^t,(0,1)^t,(1,1)^t$ form a witness. The excess is one on $\{a,b\}$ and zero on every other subset. The column $(\{a\},\{b\})$ is incompatible, since a basis cannot contain both parallel elements. Nevertheless this particular witness covers that column at zero cost. Compatibility lets us contract one basis for all rows. An incompatible column can still be cheap for a particular matrix.
\end{example}

\paragraph{How a prescribed column helps.}
Suppose two candidate matrices on free positions differ by a matrix of rank at most $m$. A new position can supply $m$ independent coordinates. In the construction of Section~\ref{sec:actions}, the subsets in this position carry these coordinates in two different ways. A change of row coordinates then reveals one candidate matrix for certain rows and the other for rows of the opposite sign. Rows with neither sign incur a controlled additional cost. The resulting matrix must still dominate the target on \emph{every} word. Lemma~\ref{lem:switch} proves this by preserving all product bases. The construction is useful because guessing only a bounded number of such columns can control a linear number of free positions when $m$ grows with $t$.

\Needspace{22\baselineskip}
\subsection{Main results}
\begin{theorem}[Thresholds and list sizes]\label{thm:main}
There are constants $0<U<L$, independent of $J$, such that for each integer $J\ge2$ there is a finite loopless matroid $N[J]$ with $\sup_m A_m(N[J])<\infty$ and the following properties.
\begin{enumerate}
\item For every unbounded $\mathcal M$ and every $2\le j\le J$,
\begin{equation}\label{eq:gap}
 \widehat B_{v,j}\le \widehat B_{c,j}\le U<L\le B_{v,j}\le B_{c,j}.
\end{equation}
One rational pair of row laws gives the mean lower bound at all lengths and resolutions.
\item For $U<x<L$ in this range of orders, either model on any unbounded $\mathcal M$ has
\[
 F=\Theta(1),\qquad ct/\log(2t)\le I\le Ct.
\]
At prescribed resolution $m$, or with the cutoff $\mathcal M=[m]$, the bounds are
\[
 \log(1+F)=\Theta(1+t/m),\qquad
 \log(1+I)=\Theta(\log(2t)+t/m)
\]
uniformly in $m$ for all sufficiently large $t$. Constants here may depend on the target, order and budget.
\item For some $J<j_*\le C_*J$, with absolute $C_*$, every nonempty $\mathcal M$ satisfies
\[
 \sup_{m,i\ge1} C_{m,i}\le U < (U+L)/2\le \widehat B_{v,j_*}.
\]
At order $j_*$ the fractional width is at least exponential for $0\le x<(U+L)/2$, allowing infeasibility.
\end{enumerate}
\end{theorem}

For example, choose $J=4$ and $U<x<L$. A common resolution at least $t$ allows a linear list for every four-row demand. A fixed resolution forces exponential size. Even with no upper bound on resolution, a constant list fails. Part 3 also shows why compatible columns alone cannot determine the operational threshold. The size of $N[J]$ may grow with $J$.

The resolution dependence has a direct consequence. For fixed $2\le j\le J$ and $U<x<L$ the integer list sizes in part 2 give the following regimes, for large $t$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Prescribed common resolution & Required integer list size\\
\midrule
Fixed $m$ & $\exp(\Theta(t))$\\
$m=\lceil\sqrt t\rceil$ & $\exp(\Theta(\sqrt t))$\\
$m\ge t$ & Between $ct/\log(2t)$ and $Ct$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Related work.}
Multilinear representation replaces points by equal-dimensional spaces \cite{pvz61}. Group and incidence constructions for multilinear and almost multilinear matroids appear in \cite{kpy65,kyalmost73}. Koana and Kumabe \cite{kk} construct approximate multilinear representations of gammoids with prescribed normalized error. Normalized approximation alone does not fix the cost in \eqref{eq:excess}: a bounded nonzero rank discrepancy vanishes on normalization as $m$ grows. Here we impose domination on all subsets and count matrices which control the absolute error simultaneously on specified tests. 
 
Two classical constructions enter the proof. The passage to ordinary elements uses the natural matroid \cite{mcdiarmid,natural36}. We also need to compare the defects of \emph{arbitrary} minimizing descriptions of two ordinary subsets, including ties (Lemma~\ref{lem:expand}). The logarithmic loss in rounding a fractional cover \cite{lovasz} accounts for the linear upper bound on $I$ when $F$ is bounded, because the number of words is exponential in $t$. The lower bound diverging with $t$ requires extra structure. We derive it from submodularity across disjoint groups of positions.

\paragraph{Proof outline.}
Section~\ref{sec:thresholds} identifies the bounded-list threshold and the cases of equality. Section~\ref{sec:split} controls matrices mixing many blocks. Section~\ref{sec:seed} constructs two distributions whose average admits a cheaper paired approximation. Section~\ref{sec:array} builds an array in which a rank discrepancy can be moved to a chosen triangle. Sections~\ref{sec:layers} and~\ref{sec:two-layers} use this array twice. The first use retains a joint mean lower bound. The second lets a prescribed column choose between two approximations on other positions. We finish by proving that sufficiently many simultaneous rows prevent this choice from reducing the threshold.

\section{When the mean determines list size}\label{sec:thresholds}

\begin{lemma}[Contraction]\label{lem:adapt}
Fix any $s$ positions of a word. If their prescribed columns are compatible, one witness on the remaining positions has row costs at most the original respective costs in that context. Arbitrary prescriptions cost at most an additional $mrs$ per row.
\end{lemma}
\begin{proof}
Let $D$ be the union of the chosen adapted bases on those positions. Their columns span $mrs$ dimensions. Quotient by this span and discard these positions. Extending $D$ by every product of remaining bases proves that the quotient is a witness. For a prescribed row $Y$, its columns share at least $m\sum f(Y_i)$ dimensions with the span of $D$. Thus the original rank on $Y$ and a free word is at least the quotient rank on the free word plus this sum. For arbitrary columns first replace them by empty columns. This loses at most $mrs$ in the excess comparison by monotonicity of represented rank.
\end{proof}

In particular if $P'=(1-\xi)P+\xi Q$ with $Q$ supported on compatible columns, then $G_{m,j}(P')\ge(1-\xi)G_{m,j}(P)$.
To see why taking a maximum over rows causes no problem, condition on the positions drawn from $Q$ and their values, and contract there. The expected vector of free costs is a mixture of witness cost vectors of different lengths. Concatenate integer multiples of those witnesses in proportions approaching the mixture weights. Dividing by the combined length shows that the maximum coordinate of the expected vector is at least the expected free length times $G_{m,j}(P)$. Zero free length contributes zero.

\begin{lemma}[Individual feasibility]\label{lem:feasible}
If $\sup_m A_m(M)\le D<\infty$, each word at every $m$ has its own witness of excess at most $|\mathcal A_j|D$ in every row.
\end{lemma}
\begin{proof}
Group identical columns. For a group of size $k$, take a one-copy witness at resolution $km$. Within each element space use $k$ packets of $m$ generic vectors. On a constant row the full spaces are spanned and the excess is at most $D$. For any product of $k$ target bases the requested packets on any set $A$ contain at most $km f(A)$ vectors, hence at most the dimension available there. Independent selection (Lemma~\ref{lem:transversal} below) and finitely many nonzero minor conditions give simultaneous independence. Take the direct sum over groups.
\end{proof}

\begin{theorem}[The threshold for a bounded list]\label{thm:bounded83}
Fix an ordinary matroid, the field $\C$, an order $j\ge1$ and any nonempty menu of resolutions. In either the variable or the common model let $B$ denote the corresponding mean value $B_{v,j}$ or $B_{c,j}$ for that menu. For every $0\le b<B$, a cover by $N$ witnesses at length $t$ with allowance $bt$ on each row must satisfy
\begin{equation}\label{eq:bounded83}
                       N\log(2N)\ge c t
\end{equation}
for some $c>0$ independent of $N,t$ and all resolutions. For $b>B$ a bounded list suffices for all sufficiently large lengths. Consequently the infimum of budgets with bounded integer width equals $B$. At $b<B$, a fractional cover with resolution cutoff $m$ has weight at least $\exp(c't/m)$, improving to $\exp(c't)$ without cutoff for $j=1$. Consequently $\widehat B_{\diamond,j}=B$ for finite menus or $j=1$.
\end{theorem}

\begin{proof}[Upper bound]
In the common case first choose $m$ with $B_{m,j}<b$. In the variable case choose a resolution separately for each column distribution. By \eqref{eq:mean} every distribution has a fixed witness on some $k$ positions with all mean costs per position strictly below $b$. This holds with positive slack on a neighborhood. Use a finite subcover of the simplex and a uniform positive slack.

For each neighborhood randomly permute the positions and repeat its witness in successive blocks of $k$, using one-copy matrices at the same resolution on the remainder. For a word whose empirical law is in that neighborhood each block samples without replacement. Coupling to sampling with replacement changes the block expectation by $O(1/t)$, since the probability of a repeated index is $O(k^2/t)$ and the costs are bounded. Thus every row mean is below $bt$ by a linear margin for large $t$. A transposition changes at most two blocks. Completions for two possible next choices in permutation exposure are paired by a transposition, so the martingale differences are bounded by a constant. The bounded-difference inequality gives failure probability at most $j e^{-ct}$. A sufficiently large constant number of independent repetitions per neighborhood covers all $|\mathcal A_j|^t$ words by a union bound.
\end{proof}

\subsection{A comparison uniform in resolution}
Concentration results for functions of independent inputs often control the effect of changing one coordinate, as in the submodular bounds surveyed in \cite{vondrak}. In our problem that effect can grow with the resolution $m$. We expose influential coordinates first, as in submodular decision trees \cite{fkv82}. We will compare two expectations using only a bound on probabilities of cylinders, even when the law in the first expectation is dependent. We use an elementary mask inequality. If $D$ is nonnegative submodular on subsets of $[k]$ and $S$ has inclusion probabilities $p_1\ge\cdots\ge p_k$ after relabeling, then
\[
 \E D(S)\ge D(\varnothing)+\sum_i p_i(D([i])-D([i-1])).
\]
Add elements in order and use diminishing returns, with $[0]=\varnothing$. The right side is a convex combination of prefix values with endpoint weights $1-p_1$ and $p_k$.

Let $\mathcal A$ be a finite alphabet of subsets of $E$, containing $0=\varnothing$ and $1=E$, with $E\ne\varnothing$. For a probability $\mu$ positive on $\mathcal A$, let $p=\min_a\mu(a)$. Let $Q$ be a law on $\mathcal A^k$ satisfying
\begin{equation}\label{eq:cyl82}
 Q\{X_S=x_S\}\le e^{\alpha |S|}\prod_{i\in S}\mu(x_i)
 \qquad(S\subseteq[k],\ x_S\in\mathcal A^S).
\end{equation}
We only assume these upper bounds on cylinder probabilities. Independence under $Q$ is unnecessary.

\begin{theorem}[Adaptive submodular comparison]\label{thm:spread82}
Let $F$ be a nonnegative function on $\mathcal A^k$ of the form
\[
 F(x)=H\left(\bigcup_i\{i\}\times x_i\right)-\sum_i c_i(x_i)+c,
\]
where $H$ is submodular and the $c_i$ are arbitrary real functions. If \eqref{eq:cyl82} holds and $u=\sqrt{\alpha/2}<p$, then
\begin{equation}\label{eq:spread82}
 \left|\mathbb E_Q F-\mathbb E_{\mu^{\otimes k}}F\right|
 \le \frac{9u}{p^2(p-u)}\mathbb E_{\mu^{\otimes k}} F .
\end{equation}
The estimate is independent of the length and of the scale of the costs. Restricting $F$ by fixing coordinates preserves its functional form. If the probability law is also conditioned, one must recheck \eqref{eq:cyl82} on the remaining coordinates.
\end{theorem}
\begin{proof}
Put $M_0=\max_{\mathcal A^k}F$. First,
\begin{equation}\label{eq:max82}
 \mathbb E_{\mu^{\otimes k}}F\ge p^2 M_0.
\end{equation}
Start with a maximizing word. At every nonempty coordinate independently retain its letter with probability $p$ and otherwise use an empty letter. The expected value is at least $pM_0$ by the mask inequality, since varying the mask subtracts only a modular function. At each nonretained coordinate with original nonempty letter $a$, independently fill according to $(\mu-p\delta_a)/(1-p)$, and at each originally empty coordinate fill according to $\mu$. Each filling has empty probability at least $p$. Conditional on the retained coordinates, first draw the candidate nonempty letters and then their inclusion masks. The empty-prefix weight in that inequality gives the other factor $p$. The final law is exactly $\mu^{\otimes k}$.

For a context $z$ write $z^{i:a}$ for replacement of letter $i$ by $a$, and put
\[
 D_i(a;z)=F(z^{i:a})-F(z^{i:0}).
\]
This is nonincreasing under inclusion in the other coordinates, by submodularity across blocks. The same is true of $F(z^{i:1})-F(z^{i:a})$.

Expose the coordinates under $Q$ by a deterministic adaptive rule. Maintain lower and upper words $L,U$, initially all empty and all full. For every revealed history, every completion $z$ is between them under coordinatewise inclusion. At each unexposed position $i$ put
\[
 A_i=\max_a D_i(a;L),\qquad C_i=\max_a(-D_i(a;U)),\qquad W_i=A_i+C_i.
\]
Both summands are nonnegative by using the empty letter. Select a position of maximal $W_i$ and denote this value by $w_s$ at step $s$, resolving ties deterministically. For every completion $z$ and every letter $a$,
\[
 -C_i\le D_i(a;U)\le D_i(a;z)\le D_i(a;L)\le A_i.
\]
Thus the range over the possible letters, also after averaging the unexposed suffix with its product law, has length at most $w_s$.

Use the following rules, choosing all maximizers deterministically before observing the next letter.
\begin{enumerate}
\item If $A_i\ge w_s/3$, predict a maximizing letter $a$ and on a correct prediction replace $L_i$ by $a$.
\item Otherwise $C_i>2w_s/3$. Choose a maximizer $a$ in $C_i$. Since $U_i=1$,
\[
 C_i=\big(F(U^{i:0})-F(U)\big)+\big(F(U)-F(U^{i:a})\big).
\]
If the first summand is at least $w_s/3$, predict $0$ and on a correct prediction replace $U_i$ by $0$.
\item In the remaining case record $(i,a)$ as a charge and leave both words unchanged. Here $F(U)-F(U^{i:a})>w_s/3$.
\end{enumerate}
On a wrong prediction make no change. These updates preserve the stated inclusion bounds. Each coordinate is queried only once. In particular every charged coordinate remains full in the final upper word $U_*$, regardless of the observed answer. Since $U_*$ is contained in the upper word at the time of the charge, diminishing returns gives
\[
 F(U_*)-F(U_*^{i:a})\ge F(U)-F(U^{i:a})>w_s/3.
\]
Starting at $U_*$ perform all the recorded replacements in sequence. Each decrease is at least its value measured at $U_*$, again by diminishing returns on the other coordinates. Their sum is at most $M_0$ by nonnegativity. On the other hand every correct prediction increases $F(L)+F(U)$ by at least $w_s/3$, and the sum of such increases is at most $2M_0$. Let $J_s$ indicate a correct prediction or a recorded charge. Pathwise,
\begin{equation}\label{eq:charge82}
 \sum_s w_s J_s\le 9 M_0.
\end{equation}
Crucially, $w_s$ is predictable and nonincreasing along every path. Indeed $L$ only increases, $U$ only decreases, and both summands in the weight for any remaining position are nonincreasing.

Write $q_s$ for the conditional law of the next answer and $K_s=\mathsf D(q_s\Vert\mu)$. For any $v\ge0$ stop just before the first step with $w_s\le v$, or after all answers if there is no such step. Every stopped transcript of length $d$ is exactly a cylinder fixing $d$ distinct answers, since both the queries and the stopping rule are deterministic functions of the past. Its log likelihood ratio against the product experiment is at most $\alpha d$ by \eqref{eq:cyl82}. This ratio in logarithms is the sum of the conditional log likelihood ratios. Taking expectations and integrating over $v$ proves
\[
 \mathbb E_Q\sum_s w_s K_s\le\alpha\,\mathbb E_Q\sum_s w_s .
\]
By Pinsker's inequality and Cauchy--Schwarz,
\[
 \mathbb E_Q\sum_s w_s\|q_s-\mu\|_{\rm TV}
       \le u\,\mathbb E_Q\sum_s w_s .
\]
The conditional probability of $J_s=1$ is at least $p-\|q_s-\mu\|_{\rm TV}$. Hence \eqref{eq:charge82} gives $(p-u)\mathbb E_Q\sum_s w_s\le9M_0$.

Finally, at each node take the expectation of $F$ over the remaining coordinates under their original independent law. These numbers start at the product expectation and end at $F(X)$. Averaging the next value with $q_s$ in place of $\mu$ changes its conditional expectation by at most $w_s\|q_s-\mu\|_{\rm TV}$. Telescoping, the absolute difference in \eqref{eq:spread82} is at most $9uM_0/(p-u)$. Apply \eqref{eq:max82}.
\end{proof}

The same proof applies to a support with a least and a greatest letter under inclusion. Fix the least letter in every block, remove it from the variable letters and take the difference of the two endpoints as the new ground set. A one-letter support is deterministic.

\subsection{From a successful event to conditional means}

The distinction about conditioning matters. Uniform measure on even-parity words of $k$ fair bits satisfies \eqref{eq:cyl82} with $\alpha=(\log 2)/k$, since every proper marginal is uniform. Fixing $k-1$ bits determines the last bit, which violates this same bound for $k>1$. We will choose the fixed coordinates by maximizing a penalized density. For a uniform alphabet of size $a$, the cylinder bound with $\alpha=0.1\log a$ reads $Q(X_S=x_S)\le a^{-0.9|S|}$. This is the density condition used in the density-restoring partition of G\"o\"os, Pitassi and Watson \cite[Section~3.3]{gpw}. The idea of conditioning to control dependence also occurs in information theory, for example in \cite{kosut}. Here we need just one restriction, relative to a possibly nonuniform product law, followed by the expectation estimate of Theorem~\ref{thm:spread82}.

For a column law $P$ on $\mathcal A_j$ write $P_l$ for its row marginals. In this subsection each marginal charges $\varnothing,E$ and $p$ is a common positive lower bound on the nonzero marginal probabilities. Correlations within a column are unrestricted. Write $L_{h,l}$ for the excess of witness $h$ on row $l$. All constants below are uniform in the representation dimension.

\begin{theorem}[Conditional mean extraction]\label{thm:pin82}
Let $0<\eta<1$, $u=\eta p^3/18$, $\alpha=2u^2$, and let $h$ be any witness on $t$ copies at resolution $m$. Suppose
\[
 \pi=\Pr_{P^{\otimes t}}\{ \max_{l\le j} L_{h,l}\le bt\}>0 .
\]
There is a set $S$ of at most $\alpha^{-1}\log(1/\pi)$ positions and a fixed word $a_S$ of supported columns such that
\begin{equation}\label{eq:fixed82}
 \max_{l\le j}\mathbb E_{P^{\otimes ([t]\setminus S)}}
             L_{h,l}(a_S,X_{[t]\setminus S})\le \frac{bt}{1-\eta}.
\end{equation}
In particular, subexponential success probability implies conditional mean bounds on a subcube with only $o(t)$ positions fixed, at each fixed $\eta$.
\end{theorem}
\begin{proof}
Let $Q_0$ be the product law conditioned on success. Over all supported cylinders, including the empty specification, maximize
\[
 e^{-\alpha |S|}\frac{Q_0\{X_S=a_S\}}{\prod_{i\in S} P(a_i)}.
\]
The maximum is at least one, and the ratio without the exponential is at most $1/\pi$, proving the size bound. Conditional on this maximizing cylinder, the law $Q$ on the remaining coordinates satisfies \eqref{eq:cyl82} with $P$ in place of $\mu$, by considering larger cylinders. Summing over column letters with fixed row entries gives the same bound for each row with its marginal $P_l$. On a single row the fixed positions simply restrict the rank function to a fixed context and subtract a constant. The remaining rank excess satisfies Theorem~\ref{thm:spread82}, on the support of that marginal. Since $u\le p/2$, the relative error is at most $18u/p^3=\eta$. Under $Q$ every row costs at most $bt$. This proves \eqref{eq:fixed82}, including the trivial case of no free positions.
\end{proof}

A list might assign a different small set of influential positions to each witness. The proof repeatedly forces a whole set of such positions to be empty in every row. The central issue is that doing so can make other positions influential. The following estimate controls the total decrease over \emph{all} the disjoint sets that can arise for one witness, however many coordinates they contain.

\begin{lemma}[Total decrease on disjoint sets of coordinates]\label{lem:decrease83}
Let $F$ be as in Theorem~\ref{thm:spread82}, with $0\le F\le M$ on the whole alphabet product. Let $X$ have independent letters with $\Pr(X_i=0)\ge p>0$. For disjoint nonempty coordinate sets $S$ and arbitrary prescribed letters $a_S$,
\begin{equation}\label{eq:decrease83}
 \sum_S\mathbb E\left[(F(X^{S:0})-F(X^{S:a_S}))_+\right]
                  \le (2/p+2)M .
\end{equation}
Here $X^{S:y}$ means replacement on $S$ by $y$. Only diminishing differences between distinct coordinates and the two endpoint letters are used.
\end{lemma}
\begin{proof}
Set $\delta_S(y)=[F(y^{S:0})-F(y^{S:a_S})]_+$. This quantity depends only on letters outside $S$ and is nondecreasing in them, by submodularity across coordinates. Independently of $X$, activate each set with probability $1/2$, independently across the sets. In $Y$ set the active coordinates to $1$ and leave the rest unchanged. Write $\mathcal I$ for the inactive sets. By disjointness, whether $S$ is active has no effect on $\delta_S(Y)$. Hence
\begin{equation}\label{eq:inactive}
 \E\sum_S\delta_S(X)\le\E\sum_S\delta_S(Y)
    =2\E\sum_{S\in\mathcal I}\delta_S(Y).
\end{equation}
For $S\in\mathcal I$ bound $\delta_S(Y)$ by the sum of the positive parts of
\begin{equation}\label{eq:charges}
 F(Y^{S:0})-F(Y),\qquad F(Y)-F(Y^{S:1}),\qquad
 F(Y^{S:1})-F(Y^{S:a_S}).
\end{equation}
The restriction to inactive sets is essential here. On an active set the middle difference is zero, but the first may be positive.

For the first difference write $d_i(y)=\max_a\{F(y^{i:0})-F(y^{i:a})\}$. This is nonnegative and nondecreasing in the outside letters. Starting at $Y^{S:0}$, restore the letters $Y_i\ne0$ of $S$ one at a time. Each saving is at most $d_i(Y)$ by diminishing returns. Conditional on the activation pattern, $Y_i$ at an inactive coordinate is independent of $d_i(Y)$ and has empty probability at least $p$. Consequently
\[
 \E\sum_{i\ {\rm inactive},\,Y_i\ne0}d_i(Y)
 \le \frac{1-p}{p}\,\E\sum_{i\ {\rm inactive},\,Y_i=0}d_i(Y)
 \le \frac{1-p}{p} M .
\]
For the last inequality, perform the maximizing increases at the empty coordinates successively. Each saving can only increase as earlier coordinates increase. Their total cannot exceed $M$.

The second positive parts sum to at most $M$ by the same argument, now performing the profitable changes of whole sets to $1$. The third positive part depends only on the outside letters, so its expected sum over inactive sets equals its expected sum over active sets. On active sets we start at $Y$ and decrease to $a_S$ on each profitable set successively. As the outside letters decrease, the savings on these decreases can only increase. Thus the third expected sum is at most $M$ as well. Inserting the three bounds in \eqref{eq:inactive} gives $2((1-p)/p+1+1)M$.
\end{proof}

\begin{remark}[Why keep only inactive sets?]
Take two copies of the rank-one matroid on two parallel elements. Use the column pairs $(e_1,e_1+e_2)$ and $(e_2,e_2)$ at resolution one. Every product basis is independent. Fix the first letter at the full set. The excess as a function of the second letter is one at the empty set and zero at the full set. Thus the first term in \eqref{eq:charges} can be one on an active set, even for an actual rank excess.
\end{remark}

\begin{proof}[Lower bounds in Theorem~\ref{thm:bounded83}]
Use a maximizing column law for the variable mean game, or a maximizing law for the prescribed common resolution of the proposed cover. Mix in a small fixed proportion of the diagonal uniform law on subsets. By the mixture argument following Lemma~\ref{lem:adapt}, at every relevant resolution $m$ the resulting law $P$ satisfies
\[
             G_{m,j}(P)\ge B_0>b,
\]
where $B_0$ and a positive lower bound $p$ on all row atoms are uniform, including in the common model. Choose $\eta,\rho\in(0,1)$ so that
\[
       b'=b/(1-\eta),\qquad \gamma=(1-\rho)B_0-b'>0 .
\]
Let $\alpha$ be the constant in Theorem~\ref{thm:pin82}.
For success of probability $\pi>0$, that theorem prescribes $s\le\alpha^{-1}\log(1/\pi)$ positions with remaining means at most $b't$. Lemma~\ref{lem:adapt} gives
\[
 (t-s)B_0\le b't+mrs .
\]
Thus $\pi\le\exp[-\alpha(B_0-b')t/(B_0+mr)]$. At order one the $mrs$ term vanishes by compatibility. Integrating a fractional cover against this law proves the exponential assertions. For integer lists without a cutoff we use the following iteration.

Start with $D=\varnothing$. As long as $|D|\le\rho t$, put empty columns on $D$ and independent $P$ columns elsewhere. One of the $N$ witnesses succeeds with probability at least $1/N$. Apply the proof of Theorem~\ref{thm:pin82} to its row costs with this fixed empty context. It gives a set $S$ of at most $\alpha^{-1}\log(2N)$ free positions and a supported prescription on it for which every row has mean at most $b't$. This argument uses the original restricted costs, with no change of the witness. If $D\cup S$ is instead entirely empty and $|D\cup S|\le\rho t$, some row of this witness has mean at least $(1-\rho)tB_0$. Indeed contraction by target bases on the empty copies can only decrease the remaining excess and gives one common witness for all rows. In particular $S$ cannot be empty. Record the witness and this set, enlarge $D$ by $S$ and repeat. Stop at the first step crossing $\rho t$, counting that last step separately.

Fix a witness chosen at least once before the last step. At its first choice, keep all the then empty positions and the new prescription fixed forever for the following comparison only. On the remaining coordinates denote its row costs in this context by $F_l$. The product means are at most $b't$, so by \eqref{eq:max82}
\[
                         0\le F_l\le b't/p^2 .
\]
At each subsequent choice of the same witness before the last step there is a row $l$ for which changing the new $S$ from empty to its prescription saves at least $\gamma t$ in expectation. Restoring the first prescription and releasing all later empty constraints outside $S$ can only \emph{increase} this saving, since every released letter contains the empty letter. Thus in the fixed function $F_l$ the unconditional expected difference in \eqref{eq:decrease83} is at least $\gamma t$. The sets are disjoint. Applying Lemma~\ref{lem:decrease83} separately in every row shows that the witness occurs at most
\[
                   1+\frac{j(2/p+2)b'}{p^2\gamma}
\]
times before the last step. This includes $b=0$. At most this constant times $N$, plus one, steps each erase at most $\alpha^{-1}\log(2N)$ positions. They erase more than $\rho t$, proving \eqref{eq:bounded83}.
\end{proof}

\section{Splitting a matrix across many blocks}\label{sec:split}

A witness can mix copies even when the target rank is additive. Testing a random union of whole copies detects this mixing. We first prove a geometric inequality for row spaces, then return to matrices and restore domination. The construction later uses only the fair-cut case $\alpha=1/2$.
Let $V=\bigoplus_{i=1}^t V_i$ be finite dimensional over $\C$. Call $U\le V$ split if $U=\bigoplus_i(U\cap V_i)$. For $W\le V$ put
\[
 d_{\rm split}(W)=\min_{U\ {\rm split}}
 \big(\dim W+\dim U-2\dim(W\cap U)\big).
\]
Write $p_S$ for coordinate projection to the blocks in $S\subseteq[t]$, and
\[
 c_W(S)=\dim p_SW+\dim p_{S^c}W-\dim W.
\]
All dimensions here are unnormalized. Neither the numbers of coordinates per block nor the dimension of $W$ are bounded.

\begin{theorem}[Average cut inequality]\label{thm:cut82}
Let $0\le\alpha\le1$. If a random $S\subseteq[t]$ satisfies
$\Pr(|S\cap\{i,j\}|=1)\ge\alpha$ for all $i\ne j$, then
\begin{equation}\label{eq:cut82}
                  \mathbb E c_W(S)\ \ge\ \alpha d_{\rm split}(W).
\end{equation}
The coefficient is sharp. For a diagonal line in the sum of two one-dimensional blocks the two sides agree when the separation probability is $\alpha$.
\end{theorem}

We first give a balancing argument over $\mathbb C$. This uses the minimum-norm method in invariant theory. The density condition below is the equal-weight Brascamp--Lieb dimension condition for the block projections on $W$ (compare \cite{bcct82,cd82}). Indeed for $X\le W$ take $A=\bigoplus_i p_i X$, with $p_i$ the projection to block $i$. Conversely apply the dimension condition to $X=W\cap A$. We give the argument in detail. The variable changes will only mix coordinates \emph{within} a block. The original individual coordinate ranks need not be preserved by these changes. We use them exclusively for whole-block cuts.

\begin{lemma}[Balancing a subspace of bounded intersection density]\label{lem:balance82}
Let $N=\dim V>0$, $r=\dim W$, and $\beta=r/N$. Suppose over $\mathbb C$ that for every split subspace $A$,
\[
                  \dim(W\cap A)\le \beta\dim A .
\]
The closure in the Grassmannian of the orbit of $W$ under $\prod_i\operatorname{GL}(V_i)$ contains a subspace whose orthogonal projection $P$, for a fixed block-orthogonal Hermitian metric, satisfies $P_{ii}=\beta I_{V_i}$ for every $i$.
\end{lemma}
\begin{proof}
The cases $r=0,N$ are immediate. Fix adapted orthonormal coordinates and a nonzero volume vector $w\in\bigwedge^r W$. We show that the norm of $gw$ is bounded away from zero over all block-diagonal $g$ with $|\det g|=1$. Use a blockwise singular value decomposition
$g=u\operatorname{diag}(e^{x_1},\dots,e^{x_N})v$
with $u,v$ block unitary and $\sum x_i=0$. Fix one possible order of the coordinates by decreasing $x_i$, and write $B_l$ for the first $l$ coordinates. For each $v$ the projection of $vW$ onto $B_l$ has rank at least $\beta l$, by applying the hypothesis to $v^{-1}$ of the complementary coordinate subspace. Greedily selecting independent coordinate functionals on $vW$ in this order gives an $r$-set $I$ with nonzero Pl\"ucker coordinate $(vw)_I$ and
$|I\cap B_l|\ge\beta l$ for all $l$. The maximum of $|(vw)_I|$ over all $I$ satisfying these prefix inequalities is a continuous positive function on the compact block unitary group. Thus it has a positive lower bound, uniform also over the finitely many orders. For each such $I$, summation by parts gives $\sum_{i\in I} x_i\ge\beta\sum_i x_i=0$. This proves the claimed norm bound.

A minimizing sequence of volume vectors has a convergent subsequence, with nonzero decomposable limit $w_0$ by closedness of the Pl\"ucker cone. Its norm is minimal in the orbit closure. Let $P$ project orthogonally onto its subspace. For any block-diagonal Hermitian matrix $H$ with trace zero, $\exp(sH)w_0$ remains in this closure. Choosing an orthonormal column frame $Q$ for the limiting subspace and differentiating the Gram determinant gives
\[
 0=\left.\frac{d}{ds}\log\|\exp(sH)w_0\|^2\right|_{s=0}
   =\left.\frac{d}{ds}\log\det(Q^*\exp(2sH)Q)\right|_{s=0}
   =2\operatorname{tr}(HP).
\]
The block diagonal of $P$ is therefore scalar, and its trace fixes the scalar as $\beta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cut82}]
First consider the hypothesis of Lemma~\ref{lem:balance82}. Whole-block projection ranks are constant on the orbit and can only decrease in the limit. For the limiting projection $P$, put $C=P_{SS}$. The number of eigenvalues of $C$ strictly between zero and one, with multiplicity, equals the limiting cut cost. Indeed $\operatorname{rank} C$ is the dimension of the projected subspace, and the eigenspace at one is the intersection of the limiting subspace with $\bigoplus_{i\in S}V_i$. By $P^2=P$,
\[
 c_W(S)\ge4\operatorname{tr}(C-C^2)
      =4\sum_{i\in S,\,j\notin S}\|P_{ij}\|_F^2.
\]
Here $\|\cdot\|_F$ is the Frobenius norm. Pairing the two orientations and using the separation hypothesis gives
\begin{align}
 \mathbb E c_W(S)&\ge2\alpha\sum_{i\ne j}\|P_{ij}\|_F^2
   =2\alpha N\beta(1-\beta)\nonumber\\
 &\ge \alpha N\min(\beta,1-\beta).\label{eq:energy82}
\end{align}

For general $W$ construct a split filtration $0=A_0\subsetneq\cdots\subsetneq A_s=V$. At the first step take the largest nonzero split $A$ maximizing $\dim(W\cap A)/\dim A$. It exists uniquely since $\dim(W\cap A)$ is supermodular on split subspaces and dimension is modular, so the sum of two maximizers is a maximizer. Repeat in the quotient with the image of $W$. Write $N_l=\dim(A_l/A_{l-1})$, $W_l=(W\cap A_l)/(W\cap A_{l-1})$ in this layer and $\beta_l=\dim W_l/N_l$. Each layer satisfies the lemma's hypothesis. The $\beta_l$ decrease strictly, since a next layer with at least the preceding density would contradict maximality or the largest choice at that step. Projection to any union of blocks respects the filtration. The image of the induced map on each layer lies in the corresponding layer of the filtered image, giving
$\dim p_SW\ge\sum_l\dim p_SW_l$ and hence
$c_W(S)\ge\sum_l c_{W_l}(S)$.
Choose $A_a$ to contain precisely the initial layers with $\beta_l\ge1/2$, allowing $a=0$. Then
\[
 \mathbb E c_W(S)\ge\alpha\sum_l N_l\min(\beta_l,1-\beta_l)
 =\alpha\big(\dim W+\dim A_a-2\dim(W\cap A_a)\big).
\]
In fact $A_a$ minimizes the distance. For any split $U$, the image of $(W\cap U)\cap A_l$ in the $l$th layer lies in $W_l$ intersected with the corresponding split layer $U_l$ of $U$. Consequently $\dim(W\cap U)\le\sum_l \beta_l\dim U_l$, proving the minimum by optimizing each coefficient $1-2\beta_l$.

\end{proof}

\begin{lemma}[Repair after splitting]\label{lem:split}
Suppose a matrix with the prescribed column counts dominates the scaled ranks of a direct sum on all ordinary subsets. Its total rank may be too large. If its expected excess on a fair independent union of whole summands is at most $D$, an independent sum of witnesses on the summands has row space at distance at most $10D$ from the original. Distance here is the sum of the two codimensions of the intersection.
\end{lemma}
\begin{proof}
The total excess is at most $2D$ by subadditivity on a random set and its complement. Project generically to the prescribed total, losing at most $2D$ rows. The expected connectivity of the resulting row space is at most $2D$, so Theorem~\ref{thm:cut82} supplies a split row space at distance at most $4D$. Explicitly, if the projected and split row spaces have dimensions $a,a'$ outside their intersection, the sum of the largest target shortfalls on the individual summands is at most $a$, by testing their union. Append these numbers of generic rows in the respective summands. This keeps the slot caps and restores domination by generic rank, since the ranks before the caps increase by the numbers of added rows. Project each summand generically to its prescribed total. The dimensions before these projections are at least the prescribed totals, so at most $a'$ rows are lost in all. Indeed the split space has dimension equal to the prescribed total minus $a$ plus $a'$, and at most $a$ rows were appended. With $a+a'\le4D$, the four changes cost at most
\[
        2D+(a+a')+a+a'\le10D .
\]
Here the distance satisfies the triangle inequality since the codimension of a triple intersection in the middle space is at most the sum of the two pairwise codimensions in it. 
For use on several subsets at once, choose bases of both row spaces starting with a common basis of their intersection. Matching the common outputs and setting other new outputs to zero defines a single linear map from old column span to new. Its kernel has dimension $O(D)$, and all column discrepancies lie in one space of dimension $O(D)$. The ranks on every subset therefore differ by at most $O(D)$.
\end{proof}

\section{Two laws with a cheaper pair at their average}\label{sec:seed}

\begin{proposition}\label{prop:seed}
There exist a finite loopless ordinary matroid $M$, rational subset laws
$\mu_+,\mu_-$, rational $a>b\ge0$ and an integer $K\ge1$ with the
following properties. Write $\rho=(\mu_++\mu_-)/2$ and $\Delta=a-b$.
For every $m,t\ge1$ and every witness $g$ on $M^{\oplus t}$ at
resolution $m$,
\[
       \E_{\mu_\tau^{\otimes t}} Z_g\ge at\qquad(\tau=+,-).
\]
At each $m$ there is a witness $g_m$ on $M^{\oplus 2}$ with
$\E_{\rho^{\otimes 2}} Z_{g_m}\le2b$ and $Z_{g_m}\le2K$ everywhere.
The laws admit a rational coupling in which the two letters have
a common adapted basis, meaning one basis of $M$ containing a basis
of each letter.
\end{proposition}

We construct two summands, left and right. Within each law one summand
is tested and the other supplies an independent random basis. In the
cheap pair the left summand of each copy shares a space with the right
summand of the other. Their random intersections produce the saving.
We first design the subspaces meeting there, then force a rank
comparison against them using ordinary matroid tests.

The two experiments in the proposition differ in the timing of the choice of sign. The lower bound draws one sign for the entire word. Under $\rho^{\otimes 2}$ the signs are redrawn independently, allowing the left and right tests to meet. The proof must protect the first experiment against arbitrary mixing at every length. Lemma~\ref{lem:seedside} is the step that does so.

\subsection{Two families of subspaces}

We recall the linear form of the independent transversal theorem \cite{rado} and give the short proof to specify its use for repeated slots.
\begin{lemma}[Independent selection]\label{lem:transversal}
For subspaces $L_i$ indexed by a finite set $I$, generic vectors
$x_i\in L_i$ have joint rank
$\min_{J\subseteq I}(|I\setminus J|+\dim\sum_{j\in J}L_j)$.
\end{lemma}
\begin{proof}
The upper bound is immediate. If all sums have dimension at least
their number of terms, use induction to select independent vectors.
For a nonempty proper set attaining equality, select there first and
pass to the quotient by its sum, which preserves the inequalities for
the remaining indices. If there is no such set, choose any nonzero
vector at one index and quotient by its line. The strict inequalities
on the remaining nonempty sets suffice. This includes the singleton
case. In general adjoin to every $L_i$ the same new summand of
dimension $|I|$ minus the stated minimum, apply the independent case
and project back. A nonzero minor certifies the generic assertion.
\end{proof}

In the constructions below, finitely many generic rank conditions hold
simultaneously whenever each has a nonzero minor in the same free
parameters. One takes the product of these minors, clearing any
denominators. Rational parameters suffice for such choices. In particular, choose all initial lines, hyperplanes and vectors $g_x,u_x$ below over $\Q$ and then extend scalars to $\C$. This ensures that the coordinates in the two bases used in \eqref{eq:seedrelations} are rational.

Fix $d=1024$, $r=d+1$, and a sufficiently large integer $N$. Put
\[
 S=\C^r,\qquad V_L=S\oplus\C,\qquad V_R=S\oplus D_R,\qquad D_R=\C^d.
\]
Identify just $S$ in their sum, of dimension $2r$. The trace of a
subspace means its intersection with $S$. Choose hyperplanes
$P_1,\ldots,P_N$ in $S$ with generic normals. For $|J|=d$ write
$\ell_J=\bigcap_{a\in J}P_a$, a line lying in precisely these $P_a$.
Choose lines $s_a\subset P_a$ in no other $P_b$. Choose hyperplanes
$H_{ab}\supset P_a\cap P_b$ for $a<b$ avoiding all $s_l$, and
$H_0$ avoiding all $s_a$ and $\ell_J$. Take $d$ independent lines
$v_l$ in $H_0$ avoiding all $P_a$.

A hyperplane different from every $P_a$ contains at most
\[
       B=d^2(d-1)^2\binom{N-2}{d-2}
       \quad\text{of the}\quad C=\binom Nd\quad\text{lines }\ell_J.
\]
Indeed $d+1$ disjoint index sets give independent lines. For a fixed
$a$, $d$ index sets containing $a$ with disjoint remainders give lines
spanning $P_a$. Both generic assertions follow by prescribing the
other normals separately in each disjoint set, in the second case
after restriction to $P_a$. Thus the union of a maximal disjoint
subfamily of the counted index sets meets all of them and has size at
most $d^2$. At each of these indices the same argument on remainders
gives a set of at most $(d-1)^2$ indices meeting all the remainders.
This proves the count. Take $N$ so large that $B/C<1/(dN)$, possible
since the ratio is $O_d(N^{-2})$.

\paragraph{Terminal labels.}
Use disjoint groups of $r$ labels with two vector systems on each side.
In the regular system $g_x\in\C^r$ the designated test groups have
rank $r-1$. On the left use generic vectors in a separate generic
hyperplane for each such group. On the right use a single common
generic hyperplane for all designated labels. All other labels are
free generic vectors, including a separate group of $r$ anchors.
By Lemma~\ref{lem:transversal}, the regular bases on the left are
all $r$-sets except entire designated groups. On the right they are
the $r$-sets containing at least one free label. A terminal basis will
mean a regular basis using no anchors.

In the exceptional system choose generic ordered bases $u_x$ in the
following $r$-spaces $U_T$ for each group $T$.
\begin{itemize}
\item On the left a group with trace $P$ has space
$P+\langle(t,1)\rangle$, with distinct translates $t+P$ for repeated
traces. Take $N$ designated groups for each $P_a$, uniform over
the $N^2$ groups. Include one comparison group for each $H_{ab}$.
The anchors and one additional group $J_0$ both have trace $H_0$.
\item On the right a group with trace $\ell$ has space $D_R\oplus\ell$.
Take one designated group for each $\ell_J$ and each $v_l$.
Spread mass $1-1/N$ uniformly over the former and $1/N$ uniformly
over the latter. Include a comparison group for each $s_a$. The
anchors and an additional group $J_0$ both have trace $s_1$.
\end{itemize}
Write $\nu_i$ for the indicated test law on side $i=L,R$. Comparison
groups and $J_0$ are terminal bases. The unanchored exceptional
vectors span $V_i$, by distinct left hyperplanes and the spanning
lines $\ell_J$ on the right.

Every pair of regular bases, allowing anchors, is jointly independent
in $V_L+V_R$ in the exceptional system. Indeed every left basis
remains independent modulo any $s_a$. A proper selection in one
group has at most $r-1$ members, two distinct group spaces together
fill $V_L$, and whole allowed groups avoid $s_a$, so
Lemma~\ref{lem:transversal} applies. On the right any $d$ selected vectors can be made independent after projection to $D_R$. In a right basis the unique relation among these projections has all coefficients nonzero. At least one selected label is free in the regular system, so its exceptional vector belongs to a group with trace $s_a$ for some $a$. Keeping its private projection fixed, vary its $S$-component along $s_a$. The sum representing the relation in $S$ can then avoid any given left basis span, since that span misses $s_a$. This proves the assertion by genericity.

The trace of a random test meets the opposite anchor trace in mean
dimension $1/N$ in either direction. Two independent tests from
opposite sides meet in mean dimension
\begin{equation}\label{eq:seedmeet}
                    I_*=(1-1/N)d/N,
\end{equation}
since an ordinary right line $\ell_J$ belongs to $d$ of the $P_a$.

\begin{lemma}[Comparing random and prescribed subspaces]\label{lem:seedcompare}
For independent tests $T_1,\ldots,T_k$ with law $\nu_i$ on side $i$ and
any linear map $L$ out of $V_i^{\oplus k}$,
\[
 \E\dim L\left(\bigoplus_j U_{T_j}\right)
 \ge \min_{B_1,\ldots,B_k}\dim L\left(\bigoplus_j U_{B_j}\right)-k/N,
\]
where the $B_j$ range over comparison groups.
\end{lemma}
\begin{proof}
First let $X_j$ be independent finitely supported random vectors and
$\mathcal D_j$ nonempty comparison sets. Suppose
$p_j(T)=\Pr(X_j\in T)>1/N$ implies $T\cap\mathcal D_j\ne\varnothing$
for every subspace $T$. Let $c$ be $k$ minus the least possible rank
of a selection from the $\mathcal D_j$. At most $\dim T+c$ indices
can have $p_j(T)>1/N$, by selecting in $T$ at each such index.

Starting with all indices $I$, put $T_I=\langle X_j:j\in I\rangle$.
While $|I|-\dim T_I>c$, delete the first remaining index with
$p_j(T_I)\le1/N$. Count a deletion if it leaves the span unchanged.
Only counted deletions reduce the deficiency, by one each. Conditional
on all other vectors, repeat the rule with $X_j$ set to zero and the
same functions $p_l$. If $j$ was counted, its vector lay in the span
of the other remaining vectors through every step up to deletion.
Thus the run with zero agrees through that step and $X_j$ must lie
in its fixed deletion span, an event of probability at most $1/N$.
Consequently the expected rank is at least $k-c-k/N$.

On the left use normals to the group hyperplanes in $V_L$. A
subspace of the dual containing more than $N$ test normals contains
two from one trace $P_a$ and one from another $P_b$. The first two
span the private coordinate functional and an extended normal of
$P_a$, by distinctness of the translates. The third supplies an
extended normal of $P_b$, so the subspace contains the comparison
normal for $H_{ab}$. Embed the normals in their respective coordinates
and restrict to $\ker L$. The subspace implication passes to images
by inverse images. The required dimension equals
$kr-\dim\ker L$ plus the rank of the restricted normals, proving
the result on the left.

On the right use representatives of the trace lines in $S$. Every
subspace avoiding all $s_a$ extends to a hyperplane avoiding them
by a generic choice of normal. If it is $H_0$, the test mass is
$1/N$. Otherwise the hyperplane differs from every $P_a$ and contains
at most $d-1$ of the $v_l$, giving mass at most
$(d-1)/(dN)+B/C<1/N$. Apply the vector assertion after mapping
each representative in its own coordinate by $L$ and factoring out
$L(D_R^{\oplus k})$, whose dimension is common to both sides.
\end{proof}

\subsection{Forcing an exceptional direction}

Work on either side with $V=V_i$, $D=\dim V$ and $h=D+3$. We use
invertible block matrices
\[
 [T,Z]=\begin{pmatrix}T&0\\ Z&I\end{pmatrix}
 \quad\text{on }\C^m\oplus D_0,\qquad D_0=\C^{Dm}.
\]
Translations $t(Z)=[I,Z]$ add under composition, and
$A^{-1}t(Z)A=t(ZT)$ for $A=[T,*]$. Choose unanchored indices
$J_1$ giving a basis of the $u_x$. After separate nonzero rational
rescalings of the $g_x,u_x$ to be specified below, write
$g_x=\sum_{a\in J_0}p_{ax}g_a$ and
$u_x=\sum_{a\in J_1}q_{ax}u_a$. Introduce translations $t(Z_x)$
for all unanchored indices and $t(Z'_a)$ for $a\in J_0$, and three
generators $\widetilde H,\widetilde X,\widetilde Y$ of linear parts $H,X,Y$. Include the word relation $\widetilde H^2=1$ on the full transport. In particular $H^2=I$. With $C_0=XYX^{-1}Y^{-1}$, $a_0\in J_0$, and nonzero
rational parameters $\lambda_a$, require
\begin{equation}\label{eq:seedrelations}
\begin{aligned}
 Z_x(I-H)&=\sum_{a\in J_0}p_{ax}Z_a(I-H),&
 Z_x(I+H)&=\sum_{a\in J_1}q_{ax}Z_a(I+H),\\
 Z'_a&=\lambda_a Z_a(I+H),&
 Z_{a_0}(I-H)(C_0-2I)&=0 .
\end{aligned}
\end{equation}
These are word relations by clearing denominators and using the
conjugation rule. If $Z_{a_0}$ is injective then $E_+=\ker(H-I)$
has positive dimension. Otherwise $H=-I$ by the involution, so
$C_0=2I$, impossible since $\det C_0=1$.

At every $m$ take $Y$ to be the forward cyclic shift and put
\[
       H=\operatorname{diag}(-I_{m-1},1),\qquad
       X=\operatorname{diag}(2,2^2,\ldots,2^{m-1},1).
\]
Give these three generators zero translation parts.
The diagonal of $C_0$ is $2$ except for the last
entry $2^{1-m}$, also giving the identity for $m=1$. In $D$ blocks
of size $m$ set
\[
                 Z_x=(g_x\otimes I_{m-1})\oplus u_x,
\]
using the first $r$ coordinates of $\C^D$ for $g_x$, and define
$Z'_a$ by \eqref{eq:seedrelations}. This solves the relations with
one exceptional slot. The other slots are called regular.

\begin{lemma}[Triangulating a relation]\label{lem:seeddisc}
To a closed walk in a bipartite graph of colors $1,2$ one can attach
a triangulated disc with a third color, imposing precisely that the
transport around the walk is the identity. Given $L_0$, a connected
selection of at most $L_0$ edges meeting the top cap has trivial
loop products. Away from the caps each edge retracts to at most one
base edge, preserving loop products up to change of base point.
\end{lemma}
\begin{proof}
Pad the walk by backtracking to length at least four. Attach the
bottom of a cylindrical square grid to the walk, retaining parallel
edges. Use more than $L_0$ layers, alternating colors $1,2$ around
and up the grid. Cone each square and the top polygon separately
to vertices of color $3$. Reverse edges carry inverses. Identity
products on all faces imply identity on the boundary by cancellation,
or by sliding paths across the triangles. Conversely, if the boundary
product is identity, the successive boundary products on the abstract
disc give vertex values, which can be extended arbitrarily to the
interior. Their successive quotients give the transports. Boundary
occurrences are kept separate for this computation, so identified
bottom edges keep their prescribed values. A small selection meeting
the cap cannot reach the bottom. Off the cap collapse the verticals
and send each square center to one end of its projected bottom edge.
This deformation gives the asserted retraction. The construction
works simultaneously for any finite list of walks using separate
interiors.
\end{proof}

\paragraph{Raw labels.}
Use two vertices of colors $1,2$ connected by a reference edge
$c_0$ and parallel edges $c_x,c'_a$ for the translations, all oriented
from the first to the second. A translation loop returns along
$c_0^{-1}$. Use three separate even circles at the first vertex for
the other generators, of lengths exceeding $L_0=2(h+r+3)$.
Impose the words by Lemma~\ref{lem:seeddisc}, with the last map
written on the left in a product. The solution above extends by
taking the reference and a spanning tree containing it trivial and
assigning the prescribed loop transports on the remaining base edges.

In any connected selection of at most $L_0$ edges, the retracted
image when defined cannot cover a long circle. It therefore lies
in a tree or in a forest attached to the parallel edges. Based loops
in the selection have transports conjugate by a common change to
translations given by signed sums of the $Z_x,Z'_a$. Indeed one can
transport the base point to the first vertex along the forest and
the grid fibers. The tails cancel, and each fundamental cycle has
coefficients bounded by $L_0$ in absolute value. Near a cap the
translations are zero. Conjugation changes all translation matrices
in that component by the same invertible right factor.

The raw space is the sum of three color spaces of dimension $m$ and
$D_0$. Its labels $\mathcal U$ comprise the three color frames,
$D$ generic frame blocks forming a basis of $D_0$, and a block for
each edge $v\to w$ of transport $[T,Z]$, given by
\[
        x\longmapsto e_{\mathrm{col}(v)}x
                    -e_{\mathrm{col}(w)}Tx+Zx.
\]
Here $e_j$ includes the $j$th color space. Allow independent generic
vertex changes $A_v=[R_v,P_v]$, replacing a transport $A$ by
$A_w A A_v^{-1}$. On changing the column basis by $R_v$, the edge
now has entries $R_v,-R_wT,Z+P_wT-P_v$ in the indicated summands.

We use a list $\mathcal B$ of raw comparisons with the following
ranks in units of $m$.
\begin{itemize}
\item For each color pair take its two frames, all edges between
these colors and the $D$ last frames, of rank $D+2$.
\item Take the three edges of each face, of rank two.
\item Take each translation edge with $c_0$ and the $D$ last frames,
of rank $D+1$.
\end{itemize}
The ranks are exact in the construction. Conversely suppose the
raw frame is a basis, the comparisons are exact and each edge has
invertible endpoint projections. The first comparisons put each
edge in its stated coordinates. After normalizing the source entry
to identity, the middle color can be eliminated on a triangle.
The remaining entries are precisely those of the composite
$[T_2T_1,Z_1+Z_2T_1]$, so rank two forces the face relation. The
last comparisons force equality of the linear parts of each
translation edge and the reference. Subtracting the reference then
leaves exactly the translation of the loop in $D_0$. In particular
\eqref{eq:seedrelations} holds in these recovered coordinates.

\subsection{Verification on all subsets}

Set $W=(\C^r\otimes\C^{m-1})\oplus V$. Place $r$ anchor labels
$\mathcal V$ in $W$ using the regular and exceptional anchor vectors
slot by slot. Let $F$ map the raw space to $W$, projecting $D_0$
to the first $r$ coordinates on regular slots and acting identically
on the exceptional slot. Choose its color maps generically subject
to killing $c_0$. Add $h$ labels $\mathcal G$ forming a generic
block basis of the graph of $F$. Across the two sides keep all
spaces disjoint except for $S$ in the exceptional outputs.

\begin{lemma}[From the two rank calculations to ordinary matroids]\label{lem:seedrank}
There are ordinary ranks $f_0,f_1$ of total ranks $h,r$ on the
raw labels and on the raw and anchor labels, respectively. For
$A\subseteq\mathcal U$, $B'\subseteq\mathcal V$, $G'\subseteq\mathcal G$,
the rank
\begin{equation}\label{eq:seedtarget}
    f_i(A,B',G')=\min\{f_0(A)+|B'|+|G'|,\ h+f_1(A,B')\}
\end{equation}
defines a loopless ordinary matroid $M_i$ of rank $h+r$.
The raw restriction is $f_0$, with the indicated comparison ranks.
The rank $f_1$ on unprimed terminal edges is the regular terminal
rank, with $c_0$ and the primed edges loops in $f_1$.
The joint construction gives a witness on $M_L\oplus M_R$ with
uniformly bounded excess at every resolution.
\end{lemma}
\begin{proof}
We calculate the limits $f_0,f_1$ of the ranks divided by $m$ of
$A$ and of $(F(A),B')$, respectively. All rank remainders before
division are $O(1)$ uniformly in $m$.

\paragraph{Cycle ranks and the choice of rational scales.}
For a matrix $J$ of signed cycle coefficients, the regular scalar
cycle matrix is $[\,g_x,\ 0\,]J$. Its rank $z$ at generic independent
scales on the $g_x$ is the largest number of unprimed indices
independent both among the $g_x$ and among the rows of $J$.
Indeed expansion of minors gives distinct scale monomials for
distinct index sets. The exceptional matrix
$[\,u_x,\ 2\lambda_a u_a\,]J$ has rank at least $z$. For a
nonvanishing minor, set the $\lambda_a$ and all unneeded scales
temporarily to zero. The retained coefficient rows have full row
rank, so the chosen $u_x$ are in the cycle span. Their independence
follows by completing the regular indices to a basis. The same
argument works on both sides simultaneously with any completion
of the chosen regular independent sets to regular bases, allowing
anchors. Keep the completing exceptional vectors unscaled in the
minor. Joint independence was proved above.

Make all these rational scale and multiplier choices before writing
the relations, for \emph{every} integer matrix $J$ with the required
row indices, at most $L_0$ columns and entries bounded by $L_0$ in
absolute value. There are finitely many choices of matrices and
completions. Include the regular minors with any specified subset of the anchor columns kept fixed. In a minor with these columns, an independent selection of unprimed rows whose regular vectors extend the given anchors contributes its own scale monomial. Choose cycle columns witnessing independence of these coefficient rows and output coordinates witnessing independence of the regular vectors together with the anchors. The coefficient of this monomial is, up to sign, the product of the two nonzero minors. Such a selection of size $\min(z,r-|B'|)$ exists for an anchor set $B'$: take this many rows from a maximum selection and use the genericity of the free anchors. This proves the regular assertion also with anchors present. Thus the subsequent lengths of the relation words
cause no circular dependence. All further generic choices may
depend on $m$.

\paragraph{Raw rank.}
First take at most $h+1$ labels. On a spanning forest of the selected
edges, with $l$ edges, choose vertex coordinates making the transports
identity. This leaves the generic vertex changes free. All other
transports are now translations by the small selection property.
Subtracting forest paths by ordinary signed incidence eliminates
the colors of the remaining edges and leaves cycle blocks in $D_0$.
The invertible right factors per component do not affect their
spans. The cycle rank is $(m-1)z$ plus the exceptional rank from
the preceding calculation.

Suppose $c$ color frames and $d_0$ last frames occur. Discard the
occupied colors. For each remaining color $j$ let $L_j\subseteq\C^l$
be spanned by the incidence rows of forest vertices of that color.
If $q$ is the maximum rank obtained by taking one row from each
$L_j$, the remaining color rank is $mq$. Indeed the rows of color
$j$ lie in $L_j\otimes\C^m$, so the minimum in
Lemma~\ref{lem:transversal}, multiplied by $m$, bounds the rank.
Generic scalar multiples of identity for the $R_v$ attain it.
The last entries of all forest blocks vary freely because vertex
differences on a forest are free. After eliminating the colors,
$m(l-q)$ such columns and the last frames therefore add freely up to
capacity. Hence
\[
             f_0(A)=c+q+\min\{D,\ d_0+l-q+z\}.
\]
Replacing each count by its multiple by $m$ and $mz$ by the actual
cycle rank gives the exact rank, at least $mf_0(A)$.

\paragraph{Projected rank.}
For at most $r+1$ labels adjoin the reference for free and put it
first in the forest. Let $l'$ count the other forest edges and $z'$
be the resulting regular cycle rank. In the forest coordinates the
projected edge variations are differences of
$F_{\mathrm{col}(v)}R_v-F|_{D_0}P_v$, where $F_j$ is the $j$th
color map. Since $F|_{D_0}$ is onto, the vertex values are free
subject to the reference difference being zero. Thus the projected
forest blocks other than the reference, the projected color frames
and the projected last frames add generically up to capacity. For
this calculation one can choose the color maps first and solve
for one endpoint translation modulo $\ker(F|_{D_0})$. For the raw
calculation one instead solves for a color map, possible because
the reference has invertible projections. These are parametrizations
of the same choices, so the two generic requirements hold together.
The regular anchors are generic relative to the cycles. This gives
\[
          f_1(A,B')=\min\{r,\ |B'|+c+d_0+l'+z'\},
\]
with bounded remainder because only the exceptional slot changes
the cycle and anchor count. On terminal edges the reference produces
one cycle per edge, giving the asserted restrictions.

For either calculation the small sets suffice. The ambient dimension
is at most $m$ times the claimed total plus a constant. Within any
set take a maximal subset with limiting rank equal to cardinality,
using sizes through the claimed total. Adding any single remaining
label gives bounded rank increment, by the integer calculation
through one more than the total and the slot caps. Submodularity
bounds the entire increment by their sum. Thus the normalized limits
exist everywhere with bounded remainders and are ordinary matroid
ranks by integrality and the singleton caps. In particular every
$f_0$-independent set has full block rank. The endpoint projections
of an edge are certified in $f_0$ by adjoining the last frames and
either endpoint frame. Also $\{c_0,c_x\}$ has raw rank two since
$g_x\ne0$.

\paragraph{Joint independence.}
Suppose $f_1(A_i,B'_i)=r$ on both sides. Then on each side one can
choose $(r-|B'_i|)m$ vectors from the span of $F_i(A_i)$ such that
these vectors together with the indicated anchors on both sides
form a basis of the joint output. To see this, reduce each $A_i$
to extend $B'_i$ to a projected basis. Use
$\min(z',r-|B'_i|)$ independent cycle combinations per slot.
In the regular slots the generic anchors allow this selection.
In the exceptional slots the two-sided minor argument above permits
the selection with the anchors and a fixed completion to bases
on both sides. The remaining vectors can be supplied by the free
projected columns, whose number suffices by the formula for $f_1$.
For a nonvanishing minor these can be specialized slot by slot to
the indicated completions. This also works with no regular slots.

Adding the full graph to the raw and anchor columns gives rank
$hm+\rk(F(A),B')$ by quotienting by the graph. A partial generic
graph basis gives the minimum of that rank and
$\rk A+m(|B'|+|G'|)$. This proves \eqref{eq:seedtarget} as a
normalized limit with bounded remainder and hence as an ordinary
rank. With $G'=\varnothing$ the raw and anchor ranks add since
$f_1(A,B')\ge |B'|$ and $f_0(A)\le h$. All individual labels have
rank one. The raw frame and all anchors form a basis.

For a pair of target bases the raw sets $A_i$ must be independent
and $f_1(A_i,B'_i)=r$. Specialize the chosen graph columns on each
side so that $(h-|A_i|)m$ raw coordinates complement the raw set.
Choose the remaining $(r-|B'_i|)m$ raw coordinates inside its span
with images as just proved. Eliminating against the raw set yields
a joint basis. These are nonzero determinant conditions for all
pairs simultaneously. The ambient dimension is $(h_L+h_R+2r)m$,
where $h_i=\dim V_i+3$. Extension to bases gives domination on
every subset, and the local remainders bound the joint excess.
\end{proof}

\subsection{A distribution testing all mixing lengths}

On either side write $C(T)=\{c_x:x\in T\}$,
$C'=\{c'_a:a\in J_0\}$ and $G=\mathcal G\cup\{c_0\}$.
Write $+$ for union of label sets. Put $p=1+1/r$ and take a large
integer $q\ge2$, fixed below. Use the following unnormalized
distribution. The first two rows are called principal and dimension
tests, together the active tests. The rest are background tests.
\[
\begin{array}{lll}
 \text{test}&\text{weight}&\text{target rank}\\ \hline
 G+C(T)&\nu_i(T)&h+r-1\\
 G+C'&1/r&h\\ \hline
 \varnothing&31p&0\\
 \mathcal U&32p&h\\
 G&32p&h\\
 \mathcal V&(q-1)p&r\\
 \mathcal U+\mathcal V&qp&h+r\\
 A+\mathcal V\quad(A\in\mathcal B)&qp\ \text{each}&f_0(A)+r
\end{array}
\]
The ranks follow from \eqref{eq:seedtarget}. Equalize the two
totals $Z_i$ by increasing the smaller side's weight on
$\mathcal U+\mathcal V$, and let $\sigma_i$ be the normalized laws.

In the construction of Lemma~\ref{lem:seedrank}, before intersections
with the other side, background ranks are exact. The first three
background types have zero trace and the others have the anchor trace.
Indeed the graph projects injectively to the raw coordinates and
$c_0$ belongs to it. Modulo the graph the principal tests have
$(r-1)(m-1)$ regular and $r$ exceptional dimensions. Their local
excess is one and their trace is $U_T\cap S$, since eliminating
raw coordinates leaves precisely the selected $F$-images up to sign.
For the dimension test only the exceptional vectors of $J_0$ remain,
giving excess $r$ and the anchor trace.

\begin{lemma}[One distribution against arbitrary mixing]\label{lem:seedside}
For all sufficiently large fixed $q$, every witness $g$ on
$M_i^{\oplus t}$ at any $m,t\ge1$ satisfies
\[
                   \E_{\sigma_i^{\otimes t}} Z_g
                         \ge t(2-1/N)/Z_i .
\]
\end{lemma}
\begin{proof}
Let $z$ denote excess in this witness. Expose the set $I$ of active
positions and the background letters, deferring the active choices.
Let $Y$ be this background word with empty letters on $I$, and
$Y^+=Y+\mathcal V_I$, where the subscript indicates union over the
specified positions. Then $0\le z(Y^+)\le z(Y)$ by the anchor caps.
Put $R=\E z(Y)$. Denote by $Q$ the quotient by the span of $Y$ and
by $Q_0$ the restriction to active raw columns of the quotient by
$Y^+$. Use the same letters for their ranks. Write $D_1$ for the
maximum deficiency of a product basis of the active copies in $Q$,
and $D_0'$ for the corresponding raw deficiency relative to $f_0$
in $Q_0$. A deficiency is measured from the full number of slots.

\paragraph{Two averaging estimates.}
Reveal only the union of the active and empty types. In $Y$ this
pool is empty, and each member is active independently with probability
$1/32$. Color the members independently and uniformly with $32$
colors. For each color choose a product basis maximizing its
intersection dimension with the span of $Y$. These basis spans
sum directly by domination, and the sum of their intersection
dimensions is at most $z(Y)$ by domination after adjoining all
of them to $Y$. Averaging over colors gives the first bound in
\[
               \E D_1\le R/32,\qquad \E D_0'\le R/q .
\]
For the second bound, pool the active and anchor-only types in $Y^+$.
Use $q$ colors and adjoin raw bases, which give their full target
increments over the anchors. Each deficiency bounds also the
shortfall on subsets by extending independent sets to bases.

For a second estimate pool two types with letters $A\subseteq B$
and weights $w_A,w_B$. With everything outside fixed, excess as a
function of the positions upgraded to $B$ is nonnegative submodular,
since the target increment is modular. Its expectation is at least
$w_B/(w_A+w_B)$ times its value with all upgraded. Indeed telescope
in a fixed order and bound each sampled increment from below by the
increment with every predecessor upgraded. Thus the mean increase
on upgrading the remaining positions is at most $w_A/w_B$ times
the current mean excess.

Pool the active type, empty in $Y$, with the raw-only type.
Next, in $Y^+$ pool the active type with $A+\mathcal V$ for each
comparison $A$. Finally mark a fair independent subset $J$ of $I$
and pool the marked active type of weight $p/2$ with
$\mathcal U+\mathcal V$ in $Y^+$. These separate applications give
\begin{align*}
 c_U&=Q(\mathcal U_I)-mh|I|, &\E c_U&\le R/32,\\
 \E[Q_0(A_I)-mf_0(A)|I|]&\le R/q,&
 \E[Q_0(\mathcal U_J)-mh|J|]&\le R/(2q).
\end{align*}
These differences can be signed.

\paragraph{Repair of the raw matrices.}
Append $D_0'$ generic rows in the same slots to $Q_0$. All raw
product bases now have full rank. Let $D(I,Y)$ denote its conditional mean excess on the fair union over $J$, given $I,Y$. The preceding two estimates give $\E D(I,Y)\le3R/(2q)$, including the appended rows. Apply Lemma~\ref{lem:split} with $D(I,Y)$ at each fixed $I,Y$, then take expectations. The result is a direct sum of legal
raw witnesses at row space distance $d_0$ from $Q_0$. Including the row addition gives
\[
 \E d_0\le \E D_0'+10\E D(I,Y)\le16R/q .
\]
All choices here depend
only on $I,Y$. Call a position good if all comparisons in
$\mathcal B$ are exact in its repaired matrix. For each comparison
the sum of repaired excesses is at most
$Q_0(A_I)-mf_0(A)|I|+d_0$. Thus by integrality the number $n_0$
of other positions satisfies
$\E n_0\le17|\mathcal B|R/q$.

Using bases of the two row spaces starting with their common rows
gives a linear map from the repaired span to the raw span in $Q_0$
matching all columns modulo one space of dimension at most $d_0$.
Lift it linearly to the raw span in $Q$. The kernel from this span
to the raw span in $Q_0$ has dimension at most $c_U+D_0'$ by the
total raw lower bound. Thus one common discrepancy space of dimension
at most
\[
                        e=d_0+c_U+D_0'
\]
suffices in $Q$ for all the raw columns together.

\paragraph{Counting the remaining columns.}
In $Q$ quotient by $G_I$ and the discrepancy space. The actual raw
columns are now images of the repaired matrices under one linear map.
At every good position the recovery of \eqref{eq:seedrelations}
applies before this map. Endpoint projections are invertible by
the raw basis tests, and $Z_{a_0}$ is injective by the raw rank of
$\{c_0,c_{a_0}\}$. Thus $b_j=\dim E_+\ge1$ at good position $j$.
After eliminating the reference, terminal columns on
$E_-=\ker(H+I)$ and $E_+$ are images respectively of
$g_x\otimes E_-$ and $u_x\otimes E_+$ under maps common to all $x$
at that position, by the two expansion relations. The primed
columns span the exceptional part of $J_0$. This description is
valid in the quotient because the reference was killed there.

Put $c_G=Q(G_I)-mh|I|$. For any selection of terminal bases, one
per active position, their edge labels together with the graph labels
give a product basis by \eqref{eq:seedtarget}. Consequently $b'$
independent input directions within these terminal slots have joint
rank at least
\begin{equation}\label{eq:seedbudget}
                        b'-D_1-c_G-e
\end{equation}
in the last quotient. For full terminal bases subtract the actual
rank of $G_I$ and at most $e$ further dimensions from the basis
lower bound. For subspaces of slots complete their input directions
to bases, which also permits the invertible changes used in recovery.

Reveal the active roles. At good dimension positions keep the
$rb_j$ exceptional input directions of $J_0$ using the primed
columns, and at other dimension positions keep none. At principal
positions that are bad or have $b_j>1$, reveal the group and keep
$m(r-1)$ directions on any $r-1$ members, which extend to a terminal
basis. Let $P$ consist of the remaining principal positions, all good
with $b_j=1$. If $b''$ directions have been kept, adjoin at each
position of $P$ the full regular span and the exceptional part of
any comparison basis. The regular span is the same for every basis.
By \eqref{eq:seedbudget} the rank is at least
$b''+rm|P|-D_1-c_G-e$ for every such selection.

Modulo the kept columns and the full regular spans, apply
Lemma~\ref{lem:seedcompare} to the still independent tests on $P$.
This loses at most $|P|/N$ in expectation. Replacing the full regular
spans by those of the tests then loses at most $(m-1)|P|$, since
each regular test has rank $r-1$ per slot before mapping. Add back
the rank $mh|I|+c_G$ of $G_I$, which cancels $c_G$. Conditional
on the roles the mean active increment above target is therefore at
least
\[
             (1-1/N)|P|+\sum_{j\ \mathrm{good\ dimension}}rb_j-D_1-e.
\]
A good position was determined before revealing its role. With
weights $1,1/r$ it contributes at least $(2-1/N)/p$, whether
$b_j=1$ or $b_j\ge2$. Using $\E|I|=tp/Z_i$ and adding $z(Y)$ gives
\[
 \E Z_g\ge \frac{t(2-1/N)}{Z_i}
       +R\left(1-\frac2{32}-\frac{17+34|\mathcal B|}{q}\right).
\]
The two losses of $R/32$ come from $D_1$ and $c_U$. The other charges are $\E(d_0+D_0')\le17R/q$ and at most $2\E n_0$. Thus we may take
$q=40(1+\max_i|\mathcal B_i|)$, where $\mathcal B_i$ is the list on side $i$. This leaves a coefficient of $R$ of at least $7/80$.
\end{proof}

\subsection{Coupling and crossing the two laws}

\begin{proof}[Proof of Proposition~\ref{prop:seed}]
Set $M=M_L\oplus M_R$, $Z=Z_L+Z_R$ and $c=95p$. On each side
choose a basis $J_i(A)$ adapted to the sampled test $A$. For the
empty test, raw-only test and all tests involving anchors, take all
anchors and a raw basis adapted to the raw part. For $G$ and the
dimension test take $\mathcal G+C(J_0)$, since $\mathcal G$ spans
the test in the target. All these bases have the anchor trace in
the joint construction. For a principal test take $\mathcal G$
and the edges of a terminal basis extending $r-1$ members of its
group. This contains a basis of the test by \eqref{eq:seedtarget}.

Draw the two tests $A_L,A_R$ independently with laws $\sigma_L,\sigma_R$.
Use the following coupled letters for $\mu_+$ and $\mu_-$, respectively,
\[
               (A_L,J_R(A_R)),\qquad (J_L(A_L),A_R).
\]
Their common adapted basis is $J_L(A_L)+J_R(A_R)$. Within either
row condition on the inactive bases and contract their product.
They have full slot rank, so the remaining witness is legal and
its excess on the active tests equals the original excess. The
active tests still have product law by independence. Since
$Z_L=Z_R=Z/2$, Lemma~\ref{lem:seedside} gives the separate lower
bounds with $a=(4-2/N)/Z$.

For two independent letters of law $\rho$, pair the left summand
of each copy with the right of the other and take the direct sum
of the two witnesses from Lemma~\ref{lem:seedrank}. Before
intersections each of the four summands contributes $2/Z$ in
expectation, one unit of weight each from principal and dimension
tests. A given summand is principal with probability $1/Z$ and
has anchor trace with probability at least $1-(2+c)/Z$. The
excluded cases are its own principal and unanchored background
tests and an inactive basis chosen for a principal test. The two
inputs in each crossed pair are independent. A principal test
against an anchor trace saves $1/N$ on average in either direction,
and two principal tests save $I_*$ by \eqref{eq:seedmeet}. Thus
the total mean is at most
\[
      \frac8Z-\frac4{NZ}\left(1-\frac{2+c}Z\right)
                        -\frac{2I_*}{Z^2}=2b,\qquad
      b=a-\frac{I_*-2(2+c)/N}{Z^2}.
\]
This is strictly below $2a$ since $d(1-1/N)>2(2+c)$. Nonnegativity
gives $b\ge0$. Lemma~\ref{lem:seedrank} bounds the excess on all
inputs by a fixed $2K$ after increasing the integer $K$ if necessary.
\end{proof}
\section{An array with a movable rank discrepancy}\label{sec:array}
A matrix may place its error at one of many different tests. We need the sum of the costs of these tests to recover the full error, even when the matrix mixes many copies. We first construct the array, then prove a converse which allows arbitrary substitutes for the path spaces.

\begin{lemma}[Movable discrepancy]\label{lem:bundle}
For $n\ge1$ and even $s\ge4$ there is an integral polymatroid $D$ of rank $3n$, with three frame colors $F_1,F_2,F_3$ of $n$ individual rank-one labels each. Every other label has rank $n$. Among them are paths $z_{h-1}z_h$ and spokes $E_{ih}=x_i z_h$, where $i\in[s]$ and the spoke index runs from $0$ to $s$. Their triangles $Y_{ih}=\{E_{i,h-1},E_{ih},z_{h-1}z_h\}$ have rank $2n$.

At each $m$ and each chosen location $(i,h)$ there is an arrangement of the prescribed total rank and label dimensions scaled by $m$ dominating $mf_D$. The excess is $n$ on $Y_{ih}$, at most $n$ everywhere and zero unless the nonframe part is exactly $Y_{ih}$. The frames and path matrices may be fixed throughout. Changing the location changes the entire generating matrix by rank at most $n(s^2+2s-1)$.
\end{lemma}

\begin{proof}
\textit{Three colors.}
Take a finite properly three-colored graph and designate each three-clique as filled or marked. Use three frame points and one point per edge. The sides contain the two frame points of their colors and all corresponding edges. Each filled triangle gives a three-point line on its edge labels. Complete the simple rank-three matroid by the other two-point lines. Two different prescribed lines share at most one point.

At dimension $m$ use the coordinate frames and the graphs $v\mapsto(v,-Tv)$ of invertible transports, with inverse upon reversal. For a path product $P$ write $\partial(P)=\rk(P-I)$. This quantity is unchanged under conjugation and inversion, and $\partial(PQ)\le\partial(P)+\partial(Q)$. The rank on a filled triangle equals $2m+\partial(P)$ for its circuit product. If the marked products have $\partial(P)=m$, generic scalar vertex gauges (multiplying each edge map by the head scalar divided by the tail scalar) give a dominating arrangement with exactly these triangle errors and exact sides. Indeed, different edges of the same color pair have different vertex monomials, and a triple of edges of all three color pairs which is not a graph triangle has nonconstant product monomial. A same-side pair spans its side when its transport difference is invertible, and a three-side triple spans when its product minus identity is invertible. A triple containing a frame point is checked by projection away from it. Each required determinant is a nonzero polynomial after clearing scalar denominators. Gauges can be shared by finitely many assignments at the same dimension. Conversely, if the sides of a dominating arrangement are exact, the frame is a basis and each edge is an invertible graph in its side by pair independence. The triangle formulas apply again.

\paragraph{A fixed exterior with a square boundary.}
Use three polygonal loops based at a common vertex for $a,b,u$. Attach separate cylinders to the walks $aba^{-1}b^{-1}u^{-1}$ and $u$, with new top cycles. This can be done simplicially: for each step $v_i v_{i+1}$ take fresh top vertices $w_i,w_{i+1}$ indexed cyclically by occurrences, and triangles $v_i v_{i+1}w_i$ and $w_i v_{i+1}w_{i+1}$. Use loops of length three with no immediate backtracking in either cyclic walk. Cap the first cylinder by a triangulated disc.
For the square construction we remove a small disc from a relator cap. Before barycentric subdivision, refine the interior of the cap to have an edge with both endpoints in the interior and two incident interior triangles. For example insert a vertex in one triangle and then a second vertex in a triangle containing the first, and refine again near their joining edge if necessary. In the barycentric subdivision remove the open star of the barycenter of that edge. Its link is the induced square of its endpoints and the two face centers. Outside the disc, flat transports give the boundary product conjugate to the relator or its inverse. Conversely any assignment on the generators extends flatly over the punctured cap and cylinder, with that boundary holonomy, and over each marked annulus. This follows by transporting along a spanning tree or cutting the annulus along a radial path.
Here barycentric vertices have colors given by simplex dimension. Every three-clique of the subdivision is a flag. The top of the second cylinder becomes an induced hexagon of two colors. Cone it to a new vertex of the remaining color, filling five consecutive faces and marking the sixth. There are no other new cliques. The marked circuit transports the word $u$ up to conjugation and reversal, by cancelling the five filled faces. The same cancellation around the punctured cap identifies the square with the first walk. A flat extension on a cylinder can also be obtained by assigning arbitrary vertical transports and determining the upper and diagonal edges face by face.

\paragraph{The inserted array.}
Relabel colors so the square in order is $e,x_1,z_0,x_s$ with colors two, one, two, one. Use vertices $x_i$ of color one for $1\le i\le s$, the vertex $e$ and a path $z_0,\ldots,z_s$ of alternating colors two and three. Join every $x_i$ to $e$ and to all $z_h$. For $1\le i<s$ add a color-three vertex $c_i$ joined to
\[
                x_i,\ x_{i+1},\ e,\ z_{d_i},
       \qquad d_i=\begin{cases}s&i\ \text{odd},\\0&i\ \text{even}.\end{cases}
\]
There are no other new edges. Fill the $s^2$ triangles $x_i z_{h-1}z_h$ ($1\le h\le s$) and the four triangles at each $c_i$. These are all the new three-cliques, since the old square is induced and interior vertices have no other old neighbors. The $s^2$ triangles give the distinguished lines.

Normalize the two boundary edges incident to $e$ to identity. Choose identity transports from $e$ to all other $x_i$, along the path, and from $e,x_i,x_{i+1}$ to $c_i$. Read the transports $x_i\to z_h$ first from $0$ to $s$ on row one, then from $s$ to $0$ on row two, and so on. Adjacent rows agree at their meeting end by setting $c_i\to z_{d_i}$ to that common value. The prescribed endpoints are $x_1\to z_0$ and $x_s\to z_0$. One change across any chosen step realizes the full square defect on that distinguished triangle. Transform back to the prescribed boundary. Conversely, if every new face is flat, gauge all $e x_i$ and the path edges to identity. The four faces at each $c_i$ force agreement at the meeting end, and the other faces force constancy on each row. The square is flat. This argument uses the actual edge identifications. The inserted complex need not be a disc. 

\paragraph{Fixing the marked product.}
The triangle of the mark has one vertex of each color. In addition to its edges $x,y,z$ on color pairs $12,13,23$, respectively, introduce three labels $x',z',p$. On the three frame points, the marked edges and these three labels, prescribe the ordinary rational configuration with coordinate frame and columns
\[
 \begin{gathered}
 x=(1,1,0)^t,\quad y=(1,0,1)^t,\quad z=(0,2,-1)^t,\\
 x'=(1,2,0)^t,\quad z'=(0,1,-1)^t,\quad p=(1,1,1)^t .\end{gathered}
\]
Enlarge the two corresponding sides by $x',z'$. Keep every filled triangular line, and add all other nontrivial lines of the rational configuration off the sides. This gives a simple rank-three matroid. Indeed the original marked triple was a basis, and a filled triangle contains at most one edge of the marked triangle. The added lines meet each side in at most one label.

In an exact arrangement, normalize the edges $x,y$ to the displayed form with identity blocks. The triple $x,y,z'$ forces $z'$ as displayed. The lines through $p,x$ and the third frame point, and through $p,y$ and the second frame point, force $p$. Now $p,x',z'$ forces $x'$, and $x',y,z$ forces $z$. These assertions follow by taking the indicated intersections with the frame sides. Thus the marked product along $1\to3\to2\to1$ is $2I$, and in the reverse direction $\tfrac12 I$. On the part exterior to the array, exactness forces the square product to differ from identity in rank at least one. Otherwise the relations are exact, contradicting the determinant of a commutator.

Conversely take $u=2I$ or $\tfrac12 I$ according to the chosen orientation. Write $u=\tau I$. Read the walk $aba^{-1}b^{-1}u^{-1}$ chronologically, applying each new map on the left. For $b$ take $B e_j=e_{j-1}$ cyclically and for $a$ take $A$ diagonal with entries $\tau,\tau^2,\ldots,\tau^{m-1},1$. The walk has transport $U^{-1}B^{-1}A^{-1}BA$ with $U=\tau I$. Indeed $B^{-1}A^{-1}BA$ has diagonal $A_{jj}/A_{j-1,j-1}$, hence entries $\tau,\ldots,\tau,\tau^{1-m}$, with the last entry alone at $m=1$. The square defect has rank one. By the alternating traversal above, extend the transports flatly away from any one chosen array triangle and put this defect there. The marked triangle can be normalized to the three displayed edge blocks by vertex gauges, since its product is the specified scalar. Apply independent scalar vertex gauges everywhere, including the three marked vertices. On the rational configuration use the common coordinate rescaling that implements these last three gauges.

We verify that every target basis is preserved. The three-color determinant argument applies away from the extra labels. The replacements $x'$ for $x$ and $z'$ for $z$ have the same vertex monomials and change their transports by factors two or one half. Two labels with identical endpoints in this list already span their side. A circuit using the three marked vertices is covered by the rational configuration. On any other actual graph triangle using such a replacement, just one edge was changed and the original product was identity, so the new product minus identity is invertible. All remaining edge triples are covered by the nonconstant monomial argument or by the side checks. For triples containing $p$, work after undoing the marked coordinate rescaling. A single edge outside the rational configuration can be specialized in the limit to either endpoint frame by varying its outside vertex parameter, rescaling its columns if necessary. At least one endpoint is outside the plane of $p$ and any one other rational label, since that plane is not a side. For two outside edges on distinct sides the two ratios can be varied independently unless the edges run from the same outside vertex to two marked vertices. In the independent case specialize to two distinct frame points. In the exceptional case specialize both toward their distinct marked endpoints. On the same side the two edges span that side generically. In each case the determinant is generically nonzero. This proves all required ranks simultaneously over the infinite field, including when $m=1$. Each arrangement is exact except on its chosen three-point line, where the excess is one.

\paragraph{Alignment and grouping.}
The two endpoint transports of the alternating traversal differ by rank one. Keeping the exterior and all normalizations fixed, only the $s(s+1)$ spoke transports and the $s-1$ connector transports from $c_i$ to $z_{d_i}$ can change, each by rank at most one. Choose graph columns over the same endpoints and common generic gauges for the finite family. The path edges stay fixed.
Take $n$ independent copies of this matroid. Retain individual frame labels. Group the $n$ copies of each other point into a single label of rank $n$. Use the ranks of the unions of the underlying points. The tests $Y_{ih}$ are the three grouped edges of $x_i z_{h-1}z_h$. Using the same location in all copies proves the excess assertion, since any further nonframe label supplies an outside point in every copy.
The rank bound on changes adds over the copies. The resulting rank on label families is integral, increasing and submodular by construction.
\end{proof}

\subsection{A converse for arbitrary path spaces}
Call all labels except the $s$ paths \emph{raw}. Consider a subspace arrangement on the raw labels with rank $q$ dominating $mf_D$, of exact total rank $3M$ where $M=nm$, with dimensions capped at the scaled singleton ranks. Put $z=q-mf_D$ on these tests.
The frame spaces identify the ambient space with $V_1\oplus V_2\oplus V_3$, $\dim V_j=M$, split also into $n$ blocks of dimension $3m$ according to the copies. Every grouped edge projects isomorphically onto either endpoint color by adjoining the other two frame colors. Thus it determines an invertible transport after dropping the remaining coordinate. Write $S_i:V_1\to V_2$ for the transport on $x_i\to e$, and $T_{ih}:V_1\to V_{\operatorname{col}(z_h)}$ for that on $x_i\to z_h$. The square defect in these coordinates is
\[
           b=\rk(T_{s0}S_s^{-1}-T_{10}S_1^{-1}),
\]
by following the two paths from $e$ to $z_0$.

Let $\pi_j$ denote the projection to $V_j$, $C_j$ the entire raw side opposite that color (including both other frame colors), and $l=\sum_j z(C_j)$. Thus the unused coordinates of all edges on a given side lie in a single space of dimension $z(C_j)$. For $h\ge1$ write $R_{ih}$ for the quotient by the sum of the two spoke graphs after dropping their unused coordinates. It can be identified with the map to $V_1$
\[
 w\mapsto w_1+T_{i,h-1}^{-1} w_{a_{h-1}}+T_{ih}^{-1} w_{a_h},
 \qquad a_h=\operatorname{col}(z_h).
\]

\begin{lemma}[Inverse estimate]\label{lem:inverse}
There is a list of raw tests, with nonnegative rational weights of total $O(s)$, whose weighted sum of excesses $Z_0$ satisfies the following inequality for \emph{any} subspaces $H_1,\ldots,H_s$ of the ambient space. Put $\chi=\dim\pi_1(\sum_h H_h)$. Then
\begin{equation}\label{eq:inverse}
 n\le \sum_{i,h=1}^s\dim R_{ih} H_h
       +\sum_{h=1}^s\sum_{j=2,3}(M-\dim\pi_j H_h)
       +s\chi+4(s-1)l+ Z_0.
\end{equation}
\end{lemma}
\begin{proof}
\textit{Controlling the exterior.}
Call the fixed part including the four boundary edges but excluding the inserted vertices and edges the exterior. We claim that $b$ plus a nonnegative weighted sum of exterior excesses of total weight $O(1)$ is at least $n$. For each nonframe exterior label $v$ with space $W_v$, test it together with all frames in a uniformly random subset $J$ of the $n$ blocks. Denote these frames by $F_J$. Since the target rank is $n+2|J|$, we have
\[
  c_{W_v}(J)=z(\{v\}\cup F_J)+z(\{v\}\cup F_{J^c}).
\]
Theorem~\ref{thm:cut82} gives a split space $U_v$ at distance at most $4\mathbb E_J z(\{v\}\cup F_J)$ from $W_v$. We may take a split graph over one chosen endpoint color, at a constant factor increase of this bound. For $p$ use any color, since its projection there too is invertible. Indeed if the original distance is $d$, projection of $U_v$ to this color has kernel of dimension at most $d$ and cokernel of dimension at most $d$, using the intersection with $W_v$. Remove the kernel by a split complement and extend the resulting graph separately in each block. The final distance is at most $3d$.

Let $D_0$ be the sum of the final distances on this fixed list of labels. Replace the exterior spaces by these split graphs, keeping the frame fixed. On any subset the total rank changes by at most $D_0$. Test all exterior nontrivial lines, taking each point in all copies, and let $Z_{\rm ext}$ be the sum of their original excesses. On any exterior basis across all blocks the total deficiency of the split spaces is at most $D_0$, since the original rank was full. Thus only $O(D_0)$ blocks can miss even one exterior basis. In every other block each pair is independent and the line ranks are at least $2m$. On any one line the total shortfall below $2m$ in the omitted blocks is at most $D_0$ as well. Indeed the rank of a fixed pair in that line dropped by at most $D_0$ in total. Consequently at least $n-O(D_0)-Z_{\rm ext}$ blocks give exact exterior arrangements by integrality. Here all constants are absolute since the exterior is fixed.

For the four square edges choose the graphs over color one. Their transport matrices change by rank at most their respective distances, since they still agree on the projection of the intersection. On the exact blocks the new transports are invertible. For the maps $S_i$ at $i=1,s$ one may complete singular blocks to invertible matrices by changes of rank equal to their nullities, whose sum is at most $D_0$ by comparison with the old invertible matrices. The resulting square comparison has rank at least the number of exact blocks by the commutator obstruction. Inversion preserves rank distance between invertible matrices, so the rank of the comparison changed by at most $2D_0$. This proves the claim. More explicitly, for $B$ bases and $L'$ nontrivial lines of the single-copy exterior (both counts independent of $n,s,m$) one may use
\[
                  b+(B+2L'+2)D_0+Z_{\rm ext}\ge n .
\]
Here each basis can exclude at most $D_0$ blocks, and each line contributes at most its original excess plus $2D_0$ to the positive excesses after omitting the bad blocks.

Use the resulting exterior weights: charge each line once and each random frame test with its expectation multiplied by $12(B+2L'+2)$. Include also the $4(s-1)$ filled connector triangles at weight one. This defines $Z_0$ independently of the arrangement.

\paragraph{Comparison along the path.}
In $H_h$ take a generic subspace of dimension $\min_{j=2,3}\dim\pi_j H_h$ projecting injectively to both endpoints. In coordinates $(1,a_{h-1},a_h)$ it has the form
\[
       (D_h v,v,-P_hv),\qquad v\in J_h\subseteq V_{a_{h-1}}.
\]
Extend $P_h$ to an isomorphism. The codimension of $J_h$ is at most the sum of the two endpoint deficiencies. Set $B_0=I$ and $B_h=B_{h-1}P_h^{-1}$. Compare, on the same domain and in the same quotient for every row, the maps
\[
 S_i T_{ih}^{-1}B_h^{-1}\ :\
 J_*=\bigcap_{h=1}^s B_{h-1}J_h\ \longrightarrow\
 V_2\big/\sum_{i'=1}^s S_{i'}\pi_1\left(\sum_h H_h\right).
\]
For an argument $B_{h-1}v$ the difference between successive maps in row $i$ is $S_i(T_{i,h-1}^{-1}v-T_{ih}^{-1}P_hv)$ modulo the denominator. Adding $S_iD_hv$ does not change it. Its rank is therefore at most $\dim R_{ih}H_h$.

For a triangle $C$ at a connector, dropping unused coordinates increases its rank by at most $l$. Its product differs from identity by rank at most $z(C)+l$. Traversing the four faces at that connector gives a comparison between $T_{i,d_i} S_i^{-1}$ and $T_{i+1,d_i} S_{i+1}^{-1}$ at cost at most the sum of these four bounds. Indeed one can replace each two-edge path via $x_i$ or $x_{i+1}$ by the path via $c_i$ using two faces. Inversion and common composition preserve this bound. Traverse odd rows forward and even rows backward. Before restriction and quotient the difference of the endpoint maps has rank $b$, because $s$ is even and inversion preserves rank distance. Restoring the domain costs at most the sum of the endpoint deficiencies, counted just once across all rows. Restoring the range costs at most $s\chi$. Combining this bound on $b$ with the exterior estimate proves \eqref{eq:inverse}.
\end{proof}
\section{From arrays to ordinary matroids}\label{sec:layers}

We will use the same construction twice. A test detecting an array
error also specifies a subset of an input matroid. On the second
application we add coordinates that will let a single prescribed column
control many free positions.

\subsection{Expanding labels}

Let $f$ be a normalized, increasing, integral submodular function on a
finite set of labels. Replace label $y$ by a disjoint set $D_y$ of
$f(\{y\})$ elements and put $D(C)=\bigcup_{y\in C}D_y$. We call $D(C)$ a
complete family and often denote it simply by $C$.

\begin{lemma}[Expansion and modular defect]\label{lem:expand}
The natural matroid \cite{mcdiarmid,natural36} has rank
\begin{equation}\label{eq:expand}
 r(W)=\min_C\{f(C)+|W\setminus D(C)|\},\qquad r(D(C))=f(C).
\end{equation}
Write $\partial_f(A,B)=f(A)+f(B)-f(A\cup B)-f(A\cap B)$.
For any minimizing families $C,C'$ of $W,W'$,
\[
 \partial_r(W,W')\ge\partial_f(C,C').
\]
In any witness, replacing letters by their complete minimizing families
can only increase the excess.

Conversely, suppose subspaces assigned to the labels of several copies
dominate the sum of the scaled ranks $mf$, with equality on each label
and on the whole set. Choosing $m$ generic columns per ordinary element
in its label space gives a witness spanning each assigned space on the
complete label. For finitely many arrangements with aligned generating
lists the same coefficients can be used throughout.
\end{lemma}
\begin{proof}
Use $C\cup C'$ and $C\cap C'$ as candidates for the union and
intersection. Each element's outside cost $w(1-c)$ is submodular in its
membership indicator $w$ and its label's indicator $c$. This gives the
defect inequality. The formula is normalized and increasing with integral
increments at most one, hence gives a matroid. The singleton bounds on
$f$ give $f(C)\le f(B)+|D(C)\setminus D(B)|$ for every $B$, proving
the complete-family identity. The elements outside a minimizing family
add at most $m$ each to the represented rank, exactly their allowance in
the target. This proves the excess comparison.

For a product of ordinary bases, requests from any label family number at
most $m$ times its target rank by \eqref{eq:expand}. Thus
Lemma~\ref{lem:transversal} applies to all requested slots. Spanning each
full label is also possible by its dimension. The product of corresponding
nonzero minor polynomials over all bases and arrangements is nonzero, so
one choice over $\C$ suffices.
\end{proof}

\subsection{Labels for one application}

At one position we will choose an array, one of its paths and a version of that path. The following indices will also appear in the proof of Lemma~\ref{lem:transfer-lower}. The version index called $t$ here is local to this construction. We use $\ell$ for the number of positions in that proof.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Index or set & Role in one position\\
\midrule
$\alpha\in[k]$ & copy of the array in Lemma~\ref{lem:bundle}\\
$i,h\in[s]$ & spoke row and path step of a triangle\\
$g=(\alpha,h)$ & group determining an input set and a sign\\
$v=(\alpha,t,h)$, $t\in[T]$ & version with its own standard block $P_v$\\
$e\in\mathcal D$ & set of groups sharing a marker $Z_e$\\
\bottomrule
\end{tabular}
\end{center}

Let $M$ be loopless on $E$ with rank $r_M$, and let $\mu_+,\mu_-$ be
rational laws on its subsets. Fix a positive integer $H$. Take $s\ge4$
even, divide $[s]$ into equal halves of signs $\tau(h)=\pm1$, and list
$A_h\subseteq E$ with empirical distribution $\mu_\tau$ on each half.
We take $s$ through suitable multiples. Choose a basis $B_h$ of $A_h$.
Set $n=Hs^2$ and take $k\ge2$ independent arrays of Lemma~\ref{lem:bundle}.
Remove their path labels, retaining the other labels as \emph{raw}.
In array $\alpha$ write $V^\alpha$ for all raw labels, $F_j^\alpha$
for frame color $j$, $C_j^\alpha$ for the raw side opposite that color
(including both other frame colors), and $E^\alpha_{ih}$ for the spoke
from $x_i$ to $z_h$.

A group $g=(\alpha,h)$ has sign $\tau(g)=\tau(h)$ and $T$ versions
$v=(\alpha,t,h)$, $t\in[T]$. Write $g(v)=(\alpha,h)$ and $h(v)=h$.
Choose an integer $J\ge2$. In the first application put
$\mathcal D=\varnothing$. In the second, let $\mathcal D$ consist of
all sets of at most $J$ distinct groups containing both signs.
Introduce independent standard blocks $P_v$ of size $n$ and independent
markers $Z_e$ of size one for $e\in\mathcal D$. Size refers to rank
before multiplication by $m$. Only the following labels are available
in addition to the raw labels.
\begin{itemize}
\item Each $P_v$ has its own label. The label $\widehat x$ for $x\in E$
contains $x$ and all standard $P_w$ with $x\notin A_{h(w)}$.
\item The path label $U_v$ contains the path $z_{h-1}z_h$ in array
$\alpha$, the input set $B_h$, all standard $P_w$ with $g(w)\ne g(v)$,
and all $Z_e$ with $g(v)\in e$. It also contains a graph on $P_v$,
given by an isomorphism from that block onto the second frame color
of array $\alpha$.
\item Each $e$ has two representatives $R_{e,\tau}$, $\tau=\pm1$.
The representative contains $Z_e$ and all standard $P_w$ of sign
$-\tau$.
\end{itemize}

Here is the target rank rule, which makes sense even for a
nonrepresentable $M$. For a family $C$ write $p(C)$ for the total size
of distinct blocks $P_v$ used in either form, $b(C)$ for the number of
distinct markers used and $X(C)$ for the union of its input sets. In
each array use the raw labels in $C$ and the paths supplied by its
$U_v$, forgetting versions. Adjoin frame colors two and three to this
array whenever the graph of some such $U_v$ and the standard form of
its $P_v$ both occur in $C$. Call this \emph{enlargement}. Write
$D_\alpha(C)$ for the resulting family in the original array, whose
rank function we denote by $f_D$. Set
\begin{equation}\label{eq:layer-rank}
 f(C)=p(C)+b(C)+\sum_{\alpha=1}^k f_D(D_\alpha(C))+r_M(X(C)).
\end{equation}

If paths from distinct groups occur, every array with a path is
enlarged. We say that $C$ \emph{selects} $(\alpha,i,h)$ if its paths
come from the single group $g=(\alpha,h)$, there is no enlargement,
and the nonframe labels in $D_\alpha(C)$ are precisely the triangle
$Y_{ih}$. The selection has sign $\tau(g)$. There is at most one.
On selection, each $\widehat x$ present has $x\in A_h$, since otherwise
it supplies the standard block of a path in use. Thus
$B_h\subseteq X(C)\subseteq A_h$. Define $X^+(C)=A_h$ on selection
and $X^+(C)=X(C)$ otherwise. This preserves input rank.

A selected family of sign $\tau$ cannot contain any $R_{e,-\tau}$,
since that label supplies its path's standard block. Consequently,
if its group belongs to $e$, it contains $Z_e$, and all labels
supplying $Z_e$ there have sign $\tau$. In particular two families
selecting opposite signs have modular defect at least one in the second
application. The marker for their two groups occurs in each family and
is absent from their intersection. Its coverage rank contributes one to
the defect, and the remaining terms are submodular as shown below.

\begin{lemma}[Lifting a witness]\label{lem:lift}
Formula \eqref{eq:layer-rank} is an integral polymatroid. Denote its
ordinary expansion by $N$. For any input witness $G$ on $r$ positions,
choose one charged location per array in each position. There is a
witness $G'$ on $N^{\oplus r}$ satisfying
\begin{equation}\label{eq:lift}
 Z_{G'}(W_1,\ldots,W_r)
 \le Z_G(X^+(C_1),\ldots,X^+(C_r))
      +n\sum_{p=1}^r {\bf1}_{\{C_p\ \mathrm{selects\ a\ charged\ location}\}}
\end{equation}
for all letters $W_p$ and all minimizing descriptions $C_p$ of them.
With input fixed, changing charges on a pair of positions changes the
matrix by rank at most $2kn(s^2+2s-1)$. With charges fixed, a change of
input matrix of rank $q$ changes the lifted matrix by rank at most $q$.
These alignments hold for any fixed finite lists of choices at each $m$.
\end{lemma}
\begin{proof}
Realize the arrays by Lemma~\ref{lem:bundle}, the standard blocks by
independent $mn$-spaces and the markers by independent $m$-spaces.
First omit the input. Projecting to the standard blocks gives rank
$mp(C)$. In the kernel one has the raw labels, paths and markers,
as well as the second frame color wherever a standard occurrence can
be subtracted from a graph. These account for the kernel because each
block has just one possible graph lift. The path together with color
two spans both colors two and three. Thus the array contributions
are precisely the ranks on the indicated $D_\alpha(C)$ in these
arrangements. Enlargement gives exact rank, since the two colors span
the whole side and a nonframe point off that side completes each scalar
copy. Without enlargement an error requires selection of the charged
triangle and is at most $n$. In particular the first and third terms of
\eqref{eq:layer-rank} together are limits of subspace ranks divided by
$m$ (omit the independent markers), hence submodular and increasing.
The marker counts are sums of coverage ranks, and the last term is a
matroid rank on unions. All terms are integral.

Use the prescribed input matrix in a separate space, taking its columns
for $x$ and $B_h$ wherever indicated. The label dimensions are exact
by independence of $B_h$, and the total is exact. Domination follows
by adding the contributions. Replacing $X$ by $X^+$ can only increase
the represented rank at unchanged target rank. Lemma~\ref{lem:expand}
now gives \eqref{eq:lift}.

For alignment take the fixed graph lifts and the common array coordinates
of Lemma~\ref{lem:bundle}. Only the raw columns vary with the charge, by
rank at most $n(s^2+2s-1)$ per array. Taking the indicated input columns
with repetitions is right multiplication by a fixed matrix. The common
generic coefficients for expansion are another right multiplication,
so both bounds persist.
\end{proof}

\paragraph{The tests for the lower bound.}
Use addition for union and $\widehat A=\{\widehat x:x\in A\}$. Write
\begin{align*}
 Q_g^0&=\widehat A_h+\sum_{w:\,g(w)\ne g}P_w,&
 Q_0&=\widehat E+\sum_wP_w,\\
 \mathcal R_g&=\{R_{e,\tau(g)}:e\in\mathcal D,\ g\in e\},&
 Q_g&=Q_g^0+\mathcal R_g,\\
 Q&=Q_0+\{R_{e,\tau}: e\in\mathcal D,\ \tau=\pm1\},&
 W^\alpha_{th}&=Q_{(\alpha,h)}+U_{(\alpha,t,h)},\\
 S^\alpha_{ih}&=E^\alpha_{i,h-1}+E^\alpha_{ih},&
 G^\alpha_t&=F_2^\alpha+F_3^\alpha+\sum_h W^\alpha_{th}.
\end{align*}
A primary letter of sign $\tau$ is $W^\alpha_{th}+S^\alpha_{ih}$ with
$h$ uniform on that half and $\alpha,t,i$ independent uniform indices.
Its displayed family is minimizing and selects $(\alpha,i,h)$, so its
input is $A_h$. All standard parts of its representatives and hats are
already in $Q_g^0$, and all markers of $U_v$ occur in $Q_g$. In
particular, over $Q_g+V^\alpha$ the different versions add disjoint
increments of size $n$ in the target.

\paragraph{Preservation of compatibility in the first application.}
Suppose the input laws admit a coupling with a common adapted basis.
Draw the input pair $A,A'$ accordingly, then choose each index uniformly
among its occurrences in the corresponding half. Choose distinct arrays
uniformly in order, and use independent uniform versions and spoke rows.
To check modularity of the resulting primary letters $C,C'$, put
$p_*=nkTs$ and $p_0=p_*-nT$. In the absence of markers,
\begin{align*}
 f(C)&=p_0+3n+r_M(A),&
 f(C')&=p_0+3n+r_M(A'),\\
 f(C\cup C')&=p_*+6n+r_M(A\cup A'),&
 f(C\cap C')&=2p_0-p_*+r_M(A\cap A').
\end{align*}
Indeed the union contains every standard label, and both arrays
enlarge and span. In the intersection all standard blocks of the
common hats are already present. Thus the input pair's zero defect is
preserved, also on complete families after expansion. A modular pair
has a common adapted basis, obtained by extending a basis of its
intersection separately within the two sets, then extending their
independent union. Mixing both laws with the same auxiliary law at
the same rate preserves the coupling by using identical auxiliary draws.

\subsection{Transferring the lower bound through one layer}

The main difficulty in this direction is that a competing matrix can reuse dimensions for an input and a path. The independent versions of a path isolate its dimension increment. Sorting the tests across arrays will recover a common input matrix. The inverse estimate then recovers the additional cost of the paths.

\begin{lemma}[Transfer of a joint lower bound]\label{lem:transfer-lower}
Suppose the two rational input laws $\mu_\pm$ on $M$ satisfy
\[
   \frac12\sum_{\tau=\pm1}\E_{\mu_\tau^{\otimes r}} Z_g\ge ar
\]
for every resolution, every length $r$ and every common witness $g$, with $a\ge0$.
Fix $H$ and $J$ and allow either choice of the marker family, including the empty one.
For any $\varepsilon>0$, the layer with $n=Hs^2$ and sufficiently large
$s,k,T$ admits rational laws $\nu_\pm$ satisfying the same assertion with
$a$ replaced by $H+a-\varepsilon$.
Each $\nu_\tau$ assigns mass $1-\eta$ to the primary experiment of its sign
and mass $\eta$ to a common auxiliary experiment. Here $\eta>0$ can be
chosen arbitrarily small before $s,k,T$.
\end{lemma}

\begin{proof}
Choose rational $0<\eta<1/2$. In the primary experiment draw $h$ uniformly
in the specified half and $\alpha,t,i$ independently and uniformly, and use
$W^\alpha_{th}+S^\alpha_{ih}$. In the auxiliary experiment use the empty
letter with probability $1/2$ and otherwise use the equal mixture $\gamma$
of the following experiments. All tests use complete labels, and unspecified
random indices are independent and uniform.
\begin{enumerate}
\item Include each whole raw array $V^\alpha$ independently with probability $1/2$.
\item Use $\sum_\alpha V^\alpha$ or $Q$ with equal probabilities.
\item Choose $j\in\{1,2,3\}$ and take $\sum_\alpha C_j^\alpha$.
\item Choose $\alpha,t,h$ and take one of $Q_{(\alpha,h)}$, $V^\alpha$,
$W^\alpha_{th}+V^\alpha$, $G^\alpha_t$ with equal probabilities.
\item Draw a raw comparison from the weighted list for $Z_0$ in
Lemma~\ref{lem:inverse}, proportionally to its weight, and use it in every array.
\end{enumerate}

\paragraph{Control of the auxiliary tests.}
Fix a witness on $\ell$ positions at resolution $m$. Write $\mathcal E$
for its total expected excess under the equal mixture of the two product
laws. We use $O_\eta$ with constants independent of the sizes, resolution,
length and witness. For any fixed subset of positions, a product experiment
there with coordinate laws dominated by $40\gamma$, and empty letters
elsewhere, has expected excess at most $160\mathcal E/\eta^2$.
Indeed on any fixed letters the excess as a function of the set of occupied
positions is nonnegative submodular, since the target is additive. Its
expectation on independent inclusions of common probability $p$ is concave
in $p$ by the nonpositive mixed second differences. Thus thinning to
probability $p=\eta/80$ on the specified subset retains at least $p$
times the mean. For either final law, fill each unretained position
of this subset independently with the residual law after removing $p$
times the proposed coordinate law and renormalizing. Outside the subset
fill directly from the final law. Each filling law still has empty
mass at least $\eta/2$.
Realize each filling by drawing a candidate and including it independently
with probability $1-\eta/2$. The same concavity, with retained letters
fixed, preserves at least $\eta/2$ times the thinned mean. The result has
the desired final product law. The retained fraction in expectation is at least $(\eta/80)(\eta/2)$ for each sign, giving the claimed bound after averaging.

Reveal the primary positions and the common auxiliary letters elsewhere.
Use Lemma~\ref{lem:adapt} to contract bases adapted to those other letters.
This gives a single witness on the $r$ retained positions for both signs.
Its excess on primary words is bounded by the original excess with the
revealed letters present. On any other word it is bounded by the original
excess with empty letters outside the retained positions, since quotienting
decreases rank. Hence the preceding auxiliary estimates hold for this
witness uniformly in the revealed data. Assume $r>0$ and write $z$ for
its excess. We identify a test with its actual span when taking dimensions,
and put $d(A\mid B)=\dim(A+B)-\dim B$.

\paragraph{One input witness for both signs.}
Choose a fair sign once and sample $h_p$ independently within its half for
each retained position $p$. Independently choose uniform $i_p$, uniform
permutations $\alpha_p$ of the arrays and uniform permutations $t_{pu}$ of
the versions, independently for all $p,u$. Here $u$ and $v$ index slots in these permutations. The actual version at position $p$ is the triple $(\alpha_p(u),t_{pu}(v),h_p)$. For $u\in[k]$ and $v\in[T]$ put
\[
\begin{aligned}
 Q_u&=\sum_p Q_{(\alpha_p(u),h_p)},&
 V_u&=\sum_p V^{\alpha_p(u)},\\
 W_{uv}&=\sum_p W^{\alpha_p(u)}_{t_{pu}(v),h_p},&
 S_u&=\sum_p S^{\alpha_p(u)}_{i_p h_p}.
\end{aligned}
\]
All summands carry their position labels. Put $\mathcal Q=\sum_p Q$,
$\mathcal V=\sum_u V_u$, $\mathcal S=\sum_u S_u$.
For fixed $u,v$ the primary word is distributed as $W_{uv}+S_u$.
All auxiliary words used below have product laws conditional on the sign
when averaging the indicated independent choices. Restricting $h_p$ to a
half costs a factor of two, already allowed in $40\gamma$.

Let $Q_*$ consist at each position of all standard labels and the hats on
$A_{h_p}$. Quotient by all standard labels, which are jointly independent
by domination and their caps. The hatted spaces now dominate the input
ranks at scale $m$ on every word. By the independent selection argument
of Lemma~\ref{lem:expand}, take $m$ generic columns in each and project
generically to the input total. Indeed on each input product basis every
subfamily has dimension at least $m$ times its size, so all product bases
survive simultaneously. This yields one legal input witness $g$ independent
of the sign, indices and permutations, with $z(Q_*)\ge Z_g((A_{h_p})_p)$.

Sort the $k$ families $Q_u$ by multiplicity, taking as level $j$ the labels
present at least $j$ times. The sum of actual ranks cannot increase.
Replacing incomparable sets by their intersection and union preserves
multiplicities and strictly increases the sum of squared cardinalities
until a chain is reached. The target rank sum is unchanged. Indeed at
each position the hats occur at all levels, together with every standard
block they need. The representatives have only one sign there, so each
contributes one distinct marker and all its required standards occur at
all levels. The standard labels themselves count with multiplicity.
Each standard label occurs at least $k-1$ times. A representative occurs
at most $J-1$ times since its group set includes the other sign.
Thus for $k>J$ the levels $J,\ldots,k-1$ all equal $Q_*$. For example, take $J=2$ and $k=4$ with markers. Across the four arrays, each representative occurs at most once, each standard label at least three times and each chosen hat four times. Levels two and three both recover the full standard family together with the chosen hats. Nonnegativity
on the other levels gives
\begin{equation}\label{eq:lower-input}
  \frac1k\sum_u\E z(Q_u)\ge (1-J/k)\,ar .
\end{equation}

\paragraph{Separating the path contribution.}
Write $L=mn$, $c_u=\dim V_u-3rL$, $H_{uv}=W_{uv}\cap V_u$ and
$\xi_{uv}=rL-d(W_{uv}\mid V_u+Q_u)$.
Over $V_u+Q_u$ each version contributes just its own private blocks
of total scaled rank $rL$, disjoint across versions. All its markers
are already present. Hence domination on the union and subadditivity
of conditional rank give $\sum_v\xi_{uv}\le z(Q_u)+c_u$.
The spokes $S_u$ have dimension $2rL$ by domination and their caps,
and in the target they span the corresponding paths. As
$W_{uv}\cap(V_u+Q_u)=Q_u+H_{uv}$, taking increments first over $Q_u+S_u$
and then over $Q_u+V_u$ gives
\[
 z(W_{uv}+S_u)=z(Q_u)-\xi_{uv}-\dim(Q_u\cap S_u)
                       +d(H_{uv}\mid S_u+Q_u).
\]
The $S_u$ sum directly by the same cap argument. The target ranks of
$\mathcal V$ and $\mathcal Q$ add, so
\[
 \sum_u\dim(Q_u\cap S_u)\le\dim(\mathcal Q\cap\mathcal V)
   \le z(\mathcal Q)+z(\mathcal V)=O_\eta(\mathcal E).
\]
Writing $\mathcal H_v=\sum_u H_{uv}$, the sum over $u$ of the last
conditional ranks is at least $d(\mathcal H_v\mid\mathcal S+\mathcal Q)$,
hence at least $d(\mathcal H_v\mid\mathcal S)-O_\eta(\mathcal E)$ since
both spaces lie in $\mathcal V$. Also $\E(z(Q_u)+c_u)=O_\eta(\mathcal E)$.
Averaging and using \eqref{eq:lower-input}, the retained primary mean obeys
\begin{equation}\label{eq:lower-primary}
 \mathcal E_r\ge (1-J/k)ar+
  \frac{1}{kT}\sum_v\E d(\mathcal H_v\mid\mathcal S)
       -O_\eta\big((1/k+1/T)\mathcal E\big).
\end{equation}

\paragraph{A common map on the raw columns.}
The raw restriction is a direct sum of $kr$ blocks $b=(p,\alpha)$,
also after ordinary expansion by \eqref{eq:expand}.
The first experiment and Lemma~\ref{lem:split} give a legal split matrix
at row space distance $O_\eta(\mathcal E)$. There is one linear map
$\Phi$ from $\mathcal V$ to the new column span with kernel of dimension
$O_\eta(\mathcal E)$, matching all columns up to a common error space of
that dimension bound. Use row bases starting with the same basis of the
intersection and keep just those common output coordinates.
The rank change on any test is $O_\eta(\mathcal E)$. In particular the
third and fifth experiments give, for the split side excesses $l_b$ and
weighted comparisons $Z_0^b$,
\[
  \sum_b l_b=O_\eta(\mathcal E),\qquad
  \sum_b Z_0^b=O_\eta(s\mathcal E).
\]
Indeed split excesses add across blocks and the comparison list has
total weight $O(s)$.

Let $R^b_{ih}$ be the quotient by the two spokes after dropping their
unused colors as in Lemma~\ref{lem:inverse}. In each block all dropped
directions lie in the unused color projections of the opposite sides,
of total dimension at most $l_b$. For fixed $v$ put
$D=\Phi(\mathcal H_v)$. Thus
\begin{equation}\label{eq:lower-project}
 d(\mathcal H_v\mid\mathcal S)\ge
   \dim\Big[\Big(\bigoplus_{b=(p,\alpha)}R^b_{i_p h_p}\Big)D\Big]
       -O_\eta(\mathcal E),
\end{equation}
since the composite map sends $\mathcal S$ into the combined error spaces.

With $v$ and all permutations fixed, let $D_\infty$ be the sum of $D$
over all path words $(h_p)_p$. With $\pi_1$ the projection onto all first
colors and expectations including the permutations, we claim
\begin{equation}\label{eq:lower-dim}
 \E\dim D\ge krL-O_\eta(k\mathcal E),\qquad
 \E\dim\pi_1 D_\infty=O_\eta(k\mathcal E).
\end{equation}
For the first estimate, the sum of the scaled target ranks of $W_{uv}$
and $V_u$ exceeds that of their union by $rL$ from the paths, giving
$\dim H_{uv}\ge rL+c_u-z(W_{uv}+V_u)$.
The addition map on $\bigoplus_u H_{uv}$ is the restriction of that on $\bigoplus_u V_u$. Bounding its kernel and using the independent frames gives
\[
 \sum_u\dim H_{uv}-\dim\sum_u H_{uv}
 \le \sum_u\dim V_u-\dim\mathcal V \le \sum_u c_u .
\]
Apply the fourth experiment and the kernel bound for $\Phi$, now averaging over the permutations.
For the second estimate let $G_{uv}=\sum_p G^{\alpha_p(u)}_{t_{pu}(v)}$.
This contains all possible $W_{uv}$ and both endpoint frames.
Adjoining $V_u$ increases the scaled target rank by $rL$, so
$\dim(G_{uv}\cap V_u)\le 2rL+c_u+z(G_{uv})$.
The two frames already supply $2rL$ dimensions mapped by $\pi_1\Phi$
into the common error space. Sum over $u$ and use the fourth experiment.

\paragraph{Local spaces for the inverse comparison.}
Order the split blocks. Let $D_b$ be the projection to block $b$ of
vectors in $D$ vanishing on earlier blocks. Then $\sum_b\dim D_b=\dim D$,
and for arbitrary block maps $R_b$,
\[
  \dim\Big[\Big(\bigoplus_b R_b\Big)D\Big]\ge\sum_b\dim R_bD_b .
\]
Lift independent images at each block by vectors vanishing on earlier
blocks and inspect the first nonzero block of a putative relation.
Define $D_{b,\infty}$ from $D_\infty$ the same way. Then
$D_b\subseteq D_{b,\infty}$ and, for the local projections $\pi^b_j$,
$\sum_b\dim\pi^b_1 D_{b,\infty}\le\dim\pi_1D_\infty$.

At fixed permutations draw $D_{bh}$ for each $b=(p,\alpha),h$ from
the conditional law of $D_b$ given $h_p=h$, using the mixture of signs.
These draws may be independent and all lie in $D_{b,\infty}$.
Since $h_p$ is uniform and $D$ is independent of the spoke rows $(i_p)_p$,
putting $R_*=\E\sum_{b=(p,\alpha)}\dim R^b_{i_p h_p}D_b$ gives
\begin{align*}
 \sum_{b,i,h}\E\dim R^b_{ih}D_{bh}&=s^2R_*,\\
 \sum_{b,h}\E(L-\dim D_{bh})&=s(krL-\E\dim D)\le O_\eta(sk\mathcal E).
\end{align*}
For $j=2,3$ and every $i$,
\[
 L-\dim\pi_j^b D_{bh}\le L-\dim D_{bh}+\dim\pi_1^b D_{b,\infty}
                                   +\dim R^b_{ih}D_{bh}.
\]
Indeed vectors vanishing in colors $1,j$ lie in the other endpoint
color, on which $R^b_{ih}$ is injective. This handles even spaces of
dimension larger than $L$. Average over $i$ before summing the endpoint
losses in Lemma~\ref{lem:inverse} applied with spaces $D_{bh}$. They cost
at most $2sR_*+O_\eta(sk\mathcal E)$ by \eqref{eq:lower-dim}.
The common first color term is bounded using $D_{b,\infty}$.
Summing the lemma over blocks now yields
\[
 krn\le (s^2+2s)R_*+O_\eta\big((s^2+sk)\mathcal E\big).
\]
By \eqref{eq:lower-project} the expected conditional rank for each $v$
is at least $R_*-O_\eta(\mathcal E)$. Insert this in
\eqref{eq:lower-primary} and average over the revealed data, allowing
$r=0$ by nonnegativity. Since $\E r=(1-\eta)\ell$, contraction gives
\[
 \mathcal E\big(1+O_\eta(1/s+1/k+1/T)\big)
 \ge (1-\eta)\ell\left((1-J/k)a+\frac{H}{1+2/s}\right).
\]
Take $\eta$ sufficiently small, then $s$ sufficiently large through the
permitted multiples and $k,T$ sufficiently large. This gives the claimed
bound uniformly in the witness, length and resolution.
\end{proof}

\section{Two applications of the lower bound}\label{sec:two-layers}

Take $M,\mu_\pm,\rho=(\mu_++\mu_-)/2,a,b,K$ from
Proposition~\ref{prop:seed}, with $\Delta=a-b>0$. Write $z_m$ for
half the excess of its specified pair witness. We use
\[
 0\le z_m\le K,\qquad \E_{\rho^{\otimes2}} z_m\le b.
\]
Fix $\varepsilon=\Delta/8$ and a positive
integer $H_2$ so large that $K^2/(4H_2)\le\varepsilon$. Choose positive
$\delta,\eta_0$ such that $2(K+H_2)(\delta+\eta_0)\le\varepsilon$.

\paragraph{Inner matroid.}
Apply Lemma~\ref{lem:transfer-lower} with $H=H_2$ without markers, setting its local order parameter to $2$ independently of the outer $J$, 
with error $\varepsilon$ and auxiliary mass less than $\delta/4$.
Write $N_2$ for the output, $\nu_\pm$ for its two rational laws and
$s_2,k_2,n_2$ for the inner parameters. Every common witness at every
length has equally weighted mean per position at least
$H_2+a-\varepsilon$. The coupling in Proposition~\ref{prop:seed} gives
an adapted coupling of $\nu_+,\nu_-$ by the marker-free construction.
By Lemma~\ref{lem:lift} the inner pairs using
the specified input witness have excess at most $2(K+n_2)$, and
changing their charges costs difference rank at most
\[
                  D_2=2k_2n_2(s_2^2+2s_2-1).
\]

\paragraph{Many coordinates of the inner matroid.}
Here $d$ denotes a new repetition count, independent of the local dimension used in Section~\ref{sec:seed}. For large fixed $d$, use $N_2^{\oplus d}$ with laws
$\nu_\tau^{\otimes d}$ as the next input. A letter is called
\emph{typical} for sign $\tau$ if it has minimizing descriptions in all
coordinates for which at most $\delta d$ coordinates fail to be primary
of that sign and the empirical law of the $d$ projections $X^+$ is
within total variation $\delta$ of $\mu_\tau$. Its probability under
that law is at least $1-\eta_0$ for sufficiently large $d$.
Indeed, sample the descriptions too, using the defining family on
primary draws. The one-coordinate projected law is within $\delta/4$
of $\mu_\tau$, and the weak law applies on the finite alphabet.
Fix witnessing descriptions wherever possible, arbitrary minimizers
otherwise. The descriptions can depend on the sign used in this test
of typicality. The pair matrices satisfy \eqref{eq:lift} for all of them.

\paragraph{Outer matroid.}
Fix an integer $H_1$ such that
\[
                H_1\ge d\big(2(K+H_2)+3K+D_2\big).
\]
Apply Lemma~\ref{lem:transfer-lower} with $H=H_1$, the markers for $J$,
and error $d\varepsilon$. Its input lower bound is
$d(H_2+a-\varepsilon)$, since a witness on $r$ copies of the new input
is a witness on $dr$ copies of $N_2$, with arbitrary mixing allowed. Put
\begin{equation}\label{eq:gap-constants}
 U=H_1+d(H_2+b+2\varepsilon),\qquad
 L=H_1+d(H_2+a-2\varepsilon).
\end{equation}
Only the outer construction requires the prescribed $J$. In particular $D_2$ was fixed before choosing $H_1$ and before introducing any outer markers. Both constants in \eqref{eq:gap-constants} are independent of $J$, and
$L-U=d\Delta/2$. The output $N[J]$ has fixed rational laws
$\omega_\pm$ satisfying
\begin{equation}\label{eq:hard-pair}
 \frac{1}{2r}\sum_{\tau=\pm1}\E_{\omega_\tau^{\otimes r}} Z_G
       \ge L
\end{equation}
for every common witness $G$ at every $m,r$. In particular
$B_{v,2}\ge L$ on every nonempty menu. We write $s,k,T$ for the
outer parameters and $n_1=H_1s^2$. We can take $k,T$ arbitrarily
large subject to the preceding estimates.

At each $m$ contract a basis in one position of an inner pair. This
gives a one-copy witness of excess at most $2(K+n_2)$ everywhere.
Use $d$ independent copies in the outer lift with arbitrary fixed
charges. Its one-copy matrix $F$ on $N[J]$ satisfies
\[
          Z_F\le C_0:=n_1+2d(K+n_2).
\]
In particular $\sup_m A_m(N[J])<\infty$. The construction of $F$
ensures that a complete label carrying $Z_e$ spans the entire
corresponding $m$-space, while labels without it have zero projection
there.

\section{One prescribed column and the cover}\label{sec:actions}

Fix a minimizing family for each ordinary letter of $N[J]$. This
determines its selection, if any, before any charges are chosen.

\begin{lemma}[One column for both signs]\label{lem:switch}
Let $Y$ be any column with $j\le J$ entries and let $A_+,A_-$ be
witness matrices on the same free positions in common coordinates
at resolution $m$, with $q=\rk(A_+-A_-)\le m$. A single witness $G$
on these positions and one additional position satisfies, for each
row $i$ and every free word $X$,
\[
 Z_G(Y_i,X)\le C_0+
 \begin{cases}
 Z_{A_\tau}(X)&\text{if $Y_i$ selects sign $\tau$},\\
 \min_\tau Z_{A_\tau}(X)+q&\text{if $Y_i$ is unselected}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
First apply one common generic projection of the two free output spaces in their shared coordinates to the prescribed total dimension. It is injective on each matrix's column span and cannot increase their difference rank. Thus basis submatrices are square and invertible. Use $q$ for the new difference rank, which only strengthens the estimate.
If at most one sign occurs, use its matrix independently of $F$, or
either matrix if no sign occurs. Any two corresponding ranks differ by
at most $q$. Otherwise let $e$ consist of the distinct selected groups
in the column, so $e\in\mathcal D$. Mark all positive carriers of
$Z_e$ in $F$, namely $R_{e,+}$ and all $U_v$ of positive sign with
$g(v)\in e$. A positive selected family contains $Z_e$ through marked
labels alone, a negative one through unmarked labels alone.

Factor $A_+-A_-=BD$ through a $q$-space and inject this space by $C$
into the marker $m$-space. Take a left inverse $P$ of $C$ supported
there. For a variable map $\Omega$ from the free output space to the
$q$-space, use the following free columns and prescribed columns,
respectively, where $y$ is an ordinary column of $F$.
\[
 \binom{A_-x}{C(D+\Omega A_+)x},\qquad
 \begin{cases}
 \binom{-BPy}{y}&\text{on marked labels},\\[2pt]
 \binom{0}{y}&\text{on other labels}.
 \end{cases}
\]
For any free product basis $I$ specialize
$\Omega=-D_I(A_+)_I^{-1}$, using all slots of the basis. The lower
free block vanishes there, so the determinant against any prescribed
basis is nonzero. Also $1+B\Omega=(A_-)_I(A_+)_I^{-1}$ is invertible.
A product of these nonzero polynomials gives a single $\Omega$
preserving every product basis and this last invertibility.

For a negative complete family the unmarked occurrence absorbs the
lower free coordinates. For a positive one the shear
$(x,y)\mapsto(x+BPy,y)$ clears all marked columns at once, leaving
the other columns there unchanged. The free upper block becomes
$(1+B\Omega)A_+$ and the same elimination applies.

For an arbitrary complete family with an unmarked occurrence the lower
free coordinates can still be eliminated and the upper perturbation
costs at most $q$. In its absence the prescribed span is the graph of
$-BP$ over the original span, including the case of zero projection.
Its dimension is unchanged and the lower free coordinates cost at most
$q$. This proves the bound against $A_-$. After the shear the roles of
the carriers reverse, proving it against $A_+$. Lemma~\ref{lem:expand}
passes all these bounds to the actual prescribed letters, without
assuming that a partial label spans the marker.
\end{proof}

\subsection{Paying for the free positions}

At each $m$ form a finite list of pairs of matrices $(A_+,A_-)$ on
two free positions. A list entry specifies outer charges, a bijection
matching the $d$ input coordinates across the two positions, and
inner charges for both signs in every matched pair. In each match use
the inner lift of the pair from Proposition~\ref{prop:seed}. For each
sign use their independent sum as input to the outer lift. The outer
charges and matching are common to both signs. Lemma~\ref{lem:lift}
at the two levels gives
\[
 \rk(A_+-A_-)\le dD_2,\qquad
              0\le Z_{A_\sigma}/2\le n_1+d(n_2+K)
              \quad(\sigma=\pm1).
\]
The first bound is independent of the outer array size. The number
$B$ of entries is independent of $m$.

For three columns $Y,X,X'$ write
$z_{i,\sigma}=Z_{A_\sigma}(X_i,X'_i)/2$ and record the number
\begin{equation}\label{eq:record}
 b_i(Y,X,X')=
 \begin{cases}
 z_{i,\tau}&\text{if $Y_i$ selects sign $\tau$},\\
 (z_{i,+}+z_{i,-})/2+dD_2&\text{otherwise}.
 \end{cases}
\end{equation}
For $l$ free pairs using the same entry with $ldD_2\le m$ and the same
prescription $Y$, Lemma~\ref{lem:switch} bounds the total cost in
each row by twice the sum of the records plus $C_0$, using independent
sums for the two free matrices. This is a pointwise bound.

\begin{lemma}[One distribution of pairs for all rows]\label{lem:actions}
For any column law $P$ with $j\le J$ rows, there is a distribution on
list entries independent of three independent columns with law $P$
such that $\E b_i\le U$ in every row. Moreover,
$C_{m,j}\le U$ at every resolution and for every finite $j\ge2$,
including $j>J$.
\end{lemma}
\begin{proof}
Fix probability weights $\lambda_i$ on the rows. In row $i$ let
$p_{i,\tau}$ be the probability of selecting sign $\tau$. Set
\[
 D_i=1-p_{i,+}-p_{i,-},\qquad x_i=p_{i,+}-p_{i,-},\qquad
 v_i=\delta+D_i+e_i,
\]
where $e_i$ is the probability of a selection with input atypical for
its sign. For the mixture with weights $\lambda_i$ let $p_{\alpha ah}$
be the probabilities of selecting each location, here using $a$ for a
spoke row. In each outer array charge a least probable location in
both free positions. Write $c_i$ for the expected outer charge per
position in row $i$ and set
$\theta=s^2\sum_\alpha\min_{a,h}p_{\alpha ah}$. Then
\begin{align}
 \sum_i\lambda_i c_i&=H_1\theta,&
 \sum_i\lambda_i D_i&\le1-\theta,\nonumber\\
 \sum_i\lambda_i(D_i+e_i)&\le1-\theta+\eta_0,&
 \left|\sum_i\lambda_i x_i\right|&\le1-\theta .
 \label{eq:mass}
\end{align}
Indeed, retaining the minimum mass at each location within each array
gives a submeasure of mass $\theta\in[0,1]$ uniform on $h$ after
normalization whenever $\theta>0$. Its signs are balanced and its
atypical fraction is at most $\eta_0$.

Take a uniform random matching. For $A_\sigma$ choose charges in each
inner array uniformly among locations of sign $-\sigma$. These choices
are independent of the letters. We claim
\begin{equation}\label{eq:action}
 \E z_{i,\sigma}\le
 c_i+d\big[b+K|x_i|+2Kv_i+H_2(1-\sigma x_i+2v_i)\big].
\end{equation}
For comparison give an unselected outer letter an independent fair sign,
so the resulting sign has mean $x_i$. Take a uniform coordinate of
the outer projection $X^+$ and apply its inner projection to $M$.
On a typical selection of sign $\tau$ the latter law is within
$\delta$ of $\mu_\tau$, and the chance of failing to be primary of
that sign is at most $\delta$. Thus the projected law is within $v_i$
of
\[
                \tfrac{1+x_i}{2}\mu_+
                 +\tfrac{1-x_i}{2}\mu_-,
\]
and the probability of an inner selection of sign $-\sigma$ is at most
$(1-\sigma x_i)/2+v_i$. Such a selection incurs expected charge
$2n_2/s_2^2=2H_2$. A uniform matched pair has independent uniform
coordinate indices, and the two outer letters are independent.
Its projected law therefore differs from $\rho^{\otimes2}$ in total
variation by at most $2v_i+|x_i|$, by coupling the two coordinates.
Use $0\le z_m\le K$, its expectation at most $b$ under
$\rho^{\otimes2}$, and \eqref{eq:lift} twice to get \eqref{eq:action}.

The comparison sign from $Y_i$ is independent of the free columns and
list choices. Averaging \eqref{eq:action} at this sign changes
$\sigma x_i$ to $x_i^2$. Since
$K|x|-H_2x^2\le K^2/(4H_2)\le\varepsilon$, we obtain
\[
 \E b_i\le c_i+d\big[H_2+b+\varepsilon+
                       2(K+H_2)v_i+D_2D_i\big].
\]
By \eqref{eq:mass} and the choice of $\delta,\eta_0$ the weighted
mean is bounded by
\[
 H_1\theta+d(H_2+b+2\varepsilon)
       +d\big[2(K+H_2)+D_2\big](1-\theta)\le U.
\]
For every $\lambda$ this bounds the weighted average of the expected
records using a distribution on list entries alone. Finite minimax
applied after averaging over the three letters gives a single such
distribution controlling all rows. Equivalently, if the convex hull
of the vectors of expectations missed $(-\infty,U]^j$, a strict
separating functional would have nonnegative coefficients and could
be normalized to contradict the weighted bound.

For a compatible coupling, every pair of entries in a column is modular.
By the marker defect and Lemma~\ref{lem:expand}, at most one selected
sign occurs in that column, regardless of $j$. Let $S$ be this sign,
or zero in its absence. Then $|x_i-\E S|\le D_i$, so \eqref{eq:mass}
gives $|\E S|\le 2(1-\theta)$ and
$\sum_i\lambda_i|x_i|\le3(1-\theta)$. Choose a common fair action
$\sigma$ independently of both free columns, without a prescription.
By \eqref{eq:action} its weighted cost is at most
\[
 H_1\theta+d(H_2+b+\varepsilon)
       +d\big[3K+2(K+H_2)\big](1-\theta)\le U.
\]
Some deterministic pair meets this weighted bound for each $\lambda$.
Equivalently, the same minimax argument and concatenation in rational
proportions give simultaneous row means at most $U$ up to arbitrary
slack. This proves the compatible assertion.
\end{proof}

\subsection{A distribution covering every word}

\begin{proposition}[Success probability at prescribed resolution]\label{prop:cover}
Fix $2\le j\le J$ and $x>U$. Write $F_{m,j,t}(x),I_{m,j,t}(x)$ for the widths on $\{m\}$. For all sufficiently large $t$, at any
prescribed resolution $m$, a finite distribution of witnesses covers
every word with probability at least $\exp[-C(1+t/m)]$. In particular,
\[
 F_{m,j,t}(x)\le \exp[C(1+t/m)],\qquad
 I_{m,j,t}(x)\le C't\exp[C(1+t/m)].
\]
For any unbounded menu a common allowed resolution gives bounded
fractional width and integer width $O(t)$.
\end{proposition}
\begin{proof}
Write $\mathcal A_j$ for the finite column alphabet. Take a large
fixed integer $q_0$ and set
\[
                      q=q_0+\lceil dD_2t/m\rceil.
\]
First consider sufficiently large $m,t$, so $m\ge2dD_2$ and $q/t$
is at most $1/4$ and as small as needed below. Reserve $q$ positions
as prescriptions. Divide the $\lfloor(t-q)/2\rfloor$ free pairs as
evenly as possible among them and use $F$ on a possible leftover.
Each group has at most $t/(2q)+1$ pairs, so its difference rank is
at most $m$. Use a single list entry per group. Apply
Lemma~\ref{lem:switch} to the group, and take the independent sum over
groups. If all prescriptions agree with the actual letters, the cost in
each row is at most twice the sum of its records plus $(q+1)C_0$.

Fix a word of empirical column law $P$ and permute its positions
uniformly. For the moment use the actual prescribed columns and draw
entries independently across groups with the distribution of
Lemma~\ref{lem:actions} for $P$. The records are bounded uniformly
in $m,t$. Each uses three distinct positions sampled without replacement,
so its expectation is at most $U+O(1/t)$. Indeed three independent draws
of positions have a collision with probability $O(1/t)$, and conditional
on no collision give the required sample. The same argument with six
draws, using the independent choices of entries, bounds the covariance
of two records in distinct groups by $O(1/t)$ in absolute value.
Within groups use the uniform bound. There are $O(t^2/q)$ ordered
pairs of records in common groups, including diagonal terms. Thus
twice the sum divided by $t$ has variance $O(1/q+1/t)$ in every row.
Choose $q_0$ sufficiently large and then the lower bounds on $m,t$
sufficiently large that $(q+1)C_0/t$ and the expectation error together
are at most $(x-U)/2$. Chebyshev's inequality and the union bound over
$j$ rows give simultaneous success with probability at least $1/2$.

To remove the dependence on the word, keep the random permutation
and guess all $q$ prescriptions and list entries independently and
uniformly. For each permutation the probability of guessing the
prescriptions is $|\mathcal A_j|^{-q}$. The uniform entries dominate
the previous product law by a factor at least $B^{-q}$. Fix one
witness for each possible choice, which requires no free letters.
The success probability for every word is at least
$(B|\mathcal A_j|)^{-q}/2$. At the finitely many smaller resolutions,
Lemma~\ref{lem:feasible} gives a witness for each word when $t$ is
large. Guessing the whole word then gives the stated bound with
a larger $C$.

Rescale this distribution by the reciprocal success bound to obtain
the fractional cover. For an integer cover sample independently
$\lceil (1+t\log|\mathcal A_j|)\exp[C(1+t/m)]\rceil$ times. The expected
number of missed words is less than one. For an unbounded menu use
any one allowed $m\ge t$ for the entire cover.
\end{proof}

In particular $\widehat B_{c,J}\le U$ for every unbounded menu. The
hard pair \eqref{eq:hard-pair} and the compatible bound of
Lemma~\ref{lem:actions} now give
\[
 \max\{\sup_{m\ge1,\,j\ge2}C_{m,j},\,\widehat B_{c,J}\}
     \le U<L\le B_{v,2}.
\]
Increasing the number of rows can only increase either threshold, and
allowing separate resolutions can only decrease it. Hence for
$2\le j\le J$,
\[
 \widehat B_{v,j}\le\widehat B_{c,j}\le U<L\le B_{v,j}\le B_{c,j}.
\]

\begin{proof}[Completion of parts 1 and 2 of Theorem~\ref{thm:main}]
The one-copy bound, the two rational laws and the inequalities just proved give part 1. The compatible bound includes $j=1$ by repeating a row. For part 2 use Proposition~\ref{prop:cover} and apply Theorem~\ref{thm:bounded83} with the full variable menu to every proposed cover. It gives $\exp(c t/m)$ as a lower bound under the cutoff and $N\log(2N)\ge c't$ without it. Either $N\ge t$ or this implies $N\ge c't/\log(2t)$. The maximum of the two logarithmic lower bounds is at least half their sum.
\end{proof}

\section{A higher order on the same matroid}\label{sec:rise}

\begin{proof}[Proof of part 3 of Theorem~\ref{thm:main}]
For $J<r\le k$ and $2\le\ell\le T$ we prove, for every nonempty
resolution set,
\begin{equation}\label{eq:rise}
 \widehat B_{c,2r\ell}\ge \widehat B_{v,2r\ell}\ge
       L_{r,\ell}:=(1-1/\ell)(1-J/r)L.
\end{equation}
The rows are indexed by a sign $\tau$, an array slot $a\in[r]$ and
a version slot $b\in[\ell]$. We couple the rows so that even after
prescribing columns, sorting the tests by multiplicity recovers the
two laws in \eqref{eq:hard-pair} on the free positions.

\paragraph{The column law.}
With a small probability $\zeta>0$ draw a uniform ordinary subset of
$N[J]$ and use it in every row. Otherwise synchronize the outer
primary or auxiliary choice of $\omega_\pm$, again using one identical
letter in the auxiliary case. For a primary column draw the outer
inputs $A_+,A_-$ with a common adapted basis. This is possible by taking
$d$ independent copies of the adapted coupling of $\nu_+,\nu_-$.
For each sign draw $h$ uniformly among the indices in its half giving
$A_h=A_\tau$, and choose a uniform spoke row $i$. Keep $h,i$ common
within that sign. Assign $r$ distinct arrays uniformly in order to the
array slots and, in each, $\ell$ distinct versions uniformly in order
to its version slots, independently of the inputs. Use the resulting
primary letters $W^\alpha_{th}+S^\alpha_{ih}$.

Write $P$ for this law. Each row of sign $\tau$ has the same marginal
$\widetilde\omega_\tau$, namely $\omega_\tau$ mixed with the uniform
subset law in proportion $\zeta$. In particular every marginal has full
support. For every common witness $G$ on $q$ positions,
\begin{equation}\label{eq:rise-marginal}
  \frac12\sum_\tau\E_{\widetilde\omega_\tau^{\otimes q}}Z_G
         \ge (1-\zeta)qL .
\end{equation}
Indeed reveal the positions of the additional diagonal draws and their
common letters. Contract bases adapted to those letters by
Lemma~\ref{lem:adapt}, apply \eqref{eq:hard-pair} on the remaining
positions and average. The zero-length case follows by nonnegativity.

\paragraph{Two rounds of sorting.}
Fix any witness on $t$ positions and prescribe any $p$ supported columns,
choosing a realization of each. Fix one sign and use the very same
arbitrary free word $X$ in all its rows. Denote the resulting excesses
by $z_{ab}(X)$, and by $z(D,X)$ the excess for prescribed word $D$.
As in Lemma~\ref{lem:transfer-lower}, sorting a list of sets into
levels of multiplicity at least $1,2,\ldots$ cannot increase the sum
of represented ranks. This holds on entire words with $X$ adjoined to
each set. To carry it over to excesses we check conservation of the
target rank sum at each prescribed position. Identical letters, including
the additional diagonal draws, remain unchanged at every level.

First sort the $\ell$ versions of each array slot $a$. At a primary
position all levels after the first give the common family
$D_a=Q_{(\alpha,h)}+S^\alpha_{ih}$. Each version adds $n_1$ to this
target rank and their union adds $\ell n_1$. Indeed the two spokes
span the path, $Q_{(\alpha,h)}$ supplies its markers and input,
and each version contributes a distinct private block. Thus the
target sum is conserved. Using $D_a$ for the resulting prescribed
word and discarding the union by nonnegativity gives
\[
            \sum_b z_{ab}(X)\ge(\ell-1)z(D_a,X).
\]

Now sort the $r$ words $D_a$. At a primary position each standard label
$P_w$ occurs at least $r-1$ times by distinctness of the arrays. Each
representative occurs at most $J-1$ times since its group set includes
the other sign. The hats occur at every level, as do all standards
needed by the hats and representatives. Only one representative of
each marker can occur within the sign. Thus the standards and marker
increments count with their multiplicities and the input rank stays
constant. The spoke pairs occur once and have additive ranks in the
union since their arrays are distinct. This proves conservation again.
Every level $J,\ldots,r-1$ gives the same prescribed word $D_{*,\tau}$,
whose primary letters are $\sum_w P_w+\widehat A_\tau$. Consequently
\[
       \sum_{a,b}z_{ab}(X)\ge (\ell-1)(r-J)z(D_{*,\tau},X).
\]

The two words $D_{*,+},D_{*,-}$ admit a common adapted product basis.
At primary positions all standards are present, so the modular defect
of the two complete families is exactly that of $A_+,A_-$, hence zero.
At every other position the letters agree. If $p=t$, the asserted lower bound on the remaining mean is zero and follows by nonnegativity. Suppose $p<t$. By Lemma~\ref{lem:adapt}
a single contraction gives a free witness $G$ with
$Z_G(X)\le z(D_{*,\tau},X)$ for either sign. Integrate within each sign
against $\widetilde\omega_\tau^{\otimes(t-p)}$. This gives the correct
expectation for every row despite using the same $X$ in the comparison.
Dividing the sum over both signs by $2r\ell$ and using
\eqref{eq:rise-marginal}, the maximum row mean after any such prescription
is at least $(t-p)(1-\zeta)L_{r,\ell}$.

\paragraph{From conditional means to covers.}
Fix $0\le x<L_{r,\ell}$ and choose $\zeta,\eta>0$ sufficiently small
that $x<(1-\eta)(1-\zeta)L_{r,\ell}$. If a witness has success
probability $\pi>0$ under $P^{\otimes t}$, Theorem~\ref{thm:pin82}
gives a prescription with $p\le C_{P,\eta}\log(1/\pi)$ and maximum
row mean at most $xt/(1-\eta)$. Hence
\[
 C_{P,\eta}\log(1/\pi)\ge p\ge
 t\left(1-\frac{x}{(1-\eta)(1-\zeta)L_{r,\ell}}\right).
\]
The resulting exponential upper bound on success is uniform over
all resolutions. Integrating the fractional covering inequalities
therefore gives exponential fractional width, proving \eqref{eq:rise}.

Finally set $\xi=(L-U)/(4L)$, $\ell=\lceil1/\xi\rceil$ and
$r=\lceil J/\xi\rceil$, taking $T,k$ large enough at the outset.
Then $J<j_*=2r\ell\le 2(1+1/\xi)^2J$ and
$L_{r,\ell}\ge(1-\xi)^2L\ge(U+L)/2$.
Thus the same matroid has bounded fractional width through order $J$
on every unbounded resolution set and exponential fractional width at
order $j_*$ throughout $U<x<(U+L)/2$.
\end{proof}

\section{Scope of the separation}
The strict gap concerns the infima of budgets. The quantifier order is $\forall J\,\exists N[J]$. In fact a bound for all orders with the same upper constant $U$ would contradict part~3 for these particular examples. No assertion at either endpoint is needed. Between the two bounds the remaining logarithmic factor for integer lists on unbounded menus is open here. The higher-order argument shows an increase in the subexponential threshold on these examples. It does not identify the first order of increase or settle equality with the bounded-list threshold there.

\paragraph{Reproducibility.}
The source contains a self-contained Python program after the document end. Remove the prefix \texttt{\%Q07} and its following space from each program line and run with Python 3.9 or later, with assertions enabled. The program enumerates the $4\,785$ submodular functions on three bits taking values in $\{0,1,2,3\}$ and checks the exposure and disjoint-set arguments, using independent bits with empty probabilities $1/2,1/3,2/3$ for the expectation tests. To include the third exposure rule, which needs an intermediate letter, the program also checks $3\,456$ paths on a four-letter alphabet. It tests the cut inequality for the $512$ row spaces $[I_3\mid B]$ with $B$ a binary $3\times3$ matrix and singleton blocks. Further tests cover the two commutator conventions, the marked configuration, expansion, sorting, and a finite-field model of the switch. These finite checks are separate from the proofs over $\C$.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}